\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\AtBeginBibliography{\raggedright}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Fin}{\mathbf{Fin}}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}

\newcommand{\Nn}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\coh}{\mathrm{coh}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\sem}[1]{[\![#1]\!]}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\DeclareMathOperator{\Sh}{Sh}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Def}{Def}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Coind}{Coind}
\DeclareMathOperator{\Cont}{Cont}

\DeclareMathOperator{\Ad}{Ad}
\newcommand{\BG}{\mathrm B}
\newcommand{\Heis}{\mathrm H}
\DeclareMathOperator{\Spl}{Spl}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\ExtAct}{ExtAct}

\DeclareMathOperator{\core}{core}

\hypersetup{pdftitle={Definability and Lifting in Model Subgroupoids},pdfauthor={Zhenyu Sun}}
\title{Definability and Lifting in Model Subgroupoids\\[4pt]
\large Model groupoids and finite homotopy semantics, I}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Naming a point in an infinite pure set makes its complement definable.
Even up to definable isomorphism the parameter cannot be removed,
although adjoining one fixed point removes the obstruction. We study
this question for restriction to a wide subgroupoid of a groupoid of
models. Under coherent restriction a coherent object descends exactly
when it has a cover by restricted coherent objects whose kernel pair
is invariant under the original arrows.

For an open normal subgroup of a profinite group we classify extensions
of finite continuous actions. On each orbit of stabilizer types, the
possible multiplicities form the additive monoid generated by the
indices of subgroups over which a normalizer extension splits. The
same stabilizers determine the automorphisms and the number of lifts.
For the center of $\SL_2(\mathbb F_5)$ the monoid is
$\langle12,20\rangle$. We realize its gaps in a theory of torsors.
For a profinite extension with finite kernel, one finite quotient
detects all possible multiplicities. Capturing every lift in each
bounded range requires precisely that there be only finitely many
open subgroups of each index.
\end{abstract}

\tableofcontents

\section{Introduction}

Let $\Omega$ be an infinite set in the language of equality and
name one element $a$. There is a bijection between $\Omega$ and
$X=\Omega\setminus\{a\}$. Can one find a bijection definable over
$a$ between $X$ and \emph{any} object definable without $a$? The
other object may be a quotient of a definable set of tuples. In
particular, its elements need have no preferred representatives.

Every candidate carries an action of $G=\Sym(\Omega)$. A definable
bijection over $a$ would transport this action to $X$, extending
the action of the stabilizer $H=G_a$. The latter action admits no
extension even as an abstract group action
(Proposition~\ref{pe:proposition}). Yet $1\amalg X$ extends, since
we can send the extra point to $a$. Thus a single orbit can change
the answer to the question of parameter elimination.

\subsection{Retaining the models and restricting the arrows}

Why should changing the arrows have anything to do with changing
the language? A formula without parameters is transported by every
isomorphism of models. After a point has been specified, only the
isomorphisms respecting that choice enter the test. In the example
above the entire change is visible inside one automorphism group.
For a general theory we need to keep track of transport between
different models as well.

We use the categorical syntax of Makkai and Reyes~\cite{MakkaiReyes}.
Butz and Moerdijk represent toposes with enough points by topological
groupoids~\cite{ButzMoerdijk}. The logical groupoids of Awodey and
Forssell~\cite{AwodeyForssell} and Forssell~\cite{ForssellGeom}
make such a description available directly in terms of models.
Breiner recovers a pretopos from equivariant global sections of a
sheaf of pretoposes~\cite[Proposition 3.2.1 and Theorem 3.2.6]{Breiner}.
Wrigley's criterion for a groupoid to admit a topology representing
a theory involves both conservativity and elimination of
parameters~\cite[Theorem 15]{Wrigley}.

We start with a presentation and vary the arrows. Passing to a
replete full subgroupoid can remove whole isomorphism classes
of models~\cite{ForssellSubgroupoids}. Here we keep every model.
Consequently equality of maps can still be tested on the same
fibres. What has changed is the set of maps, and even the objects,
that these fibres can support.

Let $G$ be an open topological groupoid presenting a coherent
topos $\E=\Sh(G)$. Let $H$ be a wide subgroupoid with the same
topological object space, the subspace topology on arrows and open
source and target maps. Write $R:\E\to\F=\Sh(H)$ for restriction.
A map $RA\to RB$ lifts precisely when its graph is invariant
under $G$ (Proposition~\ref{prop:subobjects-maps}).
For an epimorphism $p:RA\onto X$, the corresponding formula for
transport on the target would have to be
\[
                   g\,p(u)=p(gu).
\]
It is independent of the choice of $u$ precisely when the kernel
pair of $p$ is $G$-invariant. Theorem~\ref{thm:kernel-lifting}
shows why this also gives continuity.

The question about $X$ alone has an additional quantifier. If
$\F$ is coherent and $R$ preserves coherent objects, a coherent
$X$ lifts to a coherent object exactly when \emph{some} such
presentation with coherent $A$ has invariant kernel
(Theorem~\ref{thm:coherent-image}). For the punctured set of our
example, there is a surjection from ordered pairs of distinct points.
Use the first point unless it is $a$, in which case use the second.
Every presentation fails the kernel test. For a color class in
an infinite partition the difficulty occurs earlier. No finite
source atlas exists (Example~\ref{ex:red-blue}). Conversely, even
when $X$ lifts, a particular presentation may fail. Evaluation on
a coinduced action illustrates how to replace it
(Section~\ref{sec:coinduction}).

\subsection{Orbit multiplicities and lifts}

For a prescribed action of an open normal subgroup, we first test
invariance of its isomorphism class under conjugation. If this holds,
the remaining question is whether an extension by the centralizer splits
(Section~\ref{sec:centralizer}). This uses ordinary extension
theory~\cite{Brown}. Th\'evenaz considers the analogous question
for linear representations~\cite{Thevenaz}. The punctured set suggests
varying the action as well. If one copy fails to lift, what can be
said of several copies?

Let $N$ be an open normal subgroup of a profinite group $G$ and
consider continuous actions on finite sets. A transitive $N$-set
$N/K$ is specified by the $N$-conjugacy class of its open stabilizer
$K$. In any lift, translation must permute these types with constant
multiplicity on each $G$-orbit of types. Fix one such orbit and put
\begin{equation}\label{eq:intro-normalizer}
 D=N_G(K),\quad I=ND,\quad E_K=D/K,\quad W_K=N_N(K)/K,\quad Q_K=I/N\,.
\end{equation}
The $K$-fixed points in one copy of $N/K$ form a free transitive
$W_K$-set. Taking fixed points replaces all the copies of this
type by a single action of the middle group in
\begin{equation}\label{eq:intro-extension}
 1\longrightarrow W_K\longrightarrow E_K\xrightarrow{\pi} Q_K\longrightarrow1\,.
\end{equation}
The action must be free over $W_K$. A transitive summand is
therefore determined by a subgroup meeting $W_K$ trivially, or
equivalently by a splitting over its image $P$ in $Q_K$. Each
such summand accounts for $[Q_K:P]$ copies. This is where addition
enters the problem.

Let $X_{K,m}$ consist of $m$ copies of every type in the chosen
orbit and no other types. By Theorem~\ref{rl:thm:multiplicity}
it lifts exactly when
\begin{equation}\label{eq:intro-spectrum}
 m\in S_K=\left\langle [Q_K:P]\ :\ P\leq Q_K,\quad
 \pi^{-1}(P)\longrightarrow P\text{ splits}\right\rangle_{\Nn}\,.
\end{equation}
The tests for distinct orbits of types are independent. We can also
count the lifts. Let $L$ run over representatives up to $D$-conjugacy
with $K\leq L\leq D$ and $L\cap N=K$. The transitive action $G/L$
has weight $w_L=[Q_K:\pi(L/K)]$ and automorphism group of order
$a_L=|N_G(L)/L|$. Counting each isomorphism class once or
weighting it by the reciprocal of its automorphism group order
gives, respectively,
\begin{equation}\label{eq:intro-series}
 \prod_L\frac{1}{1-z^{w_L}},\qquad
 \exp\left(\sum_L\frac{z^{w_L}}{a_L}\right)\,.
\end{equation}
Only the weights $w_L$ enter the first series. In the second one,
permutations of equal summands account for the exponential.

One can subtract orbits in the Burnside ring~\cite{Bouc}. This
operation conceals a real obstruction. For $N$ the center of
$\SL_2(\mathbb F_5)$, the extension class has order two and the
virtual multiplicities form $4\Z$. Twelve and twenty regular
$N$-orbits lift, but sixteen do not. Section~\ref{lg:section}
realizes exactly this failure of parameter elimination in a theory
of torsors. The cyclic case recovers the root criterion for
permutations~\cite{Pouyanne}. For Heisenberg groups the least
degree is related to the minimal faithful permutation
degree~\cite{Johnson,EasdownPraeger}, while the least multiplicity
can grow without bound at fixed cohomological period.

When $N$ is closed but no longer open, $Q_K$ can be infinite.
One finite quotient still detects all possible multiplicities.
Whether a quotient can retain \emph{every} action of a given
bounded size is a separate finiteness question, answered in
Section~\ref{rex:sec-profinite}.

\subsection{Conventions}

We use small skeletons where necessary. A pretopos is a small
exact extensive category. Its coherent topology $J_{\coh}$ is
generated by finite families whose images cover their target.
For a classical theory $\Def(T^{\mathrm{eq}})$ denotes the Boolean
syntactic pretopos, including finite disjoint sums and definable
quotients. Exact functors between pretoposes preserve finite limits,
finite coproducts and effective quotients.

Actions are on the left unless specified otherwise. We write
$\Fin^G$ for continuous actions on finite discrete sets, $S_m$ for
the symmetric group on $m$ letters and $\Nn=\{0,1,2,\ldots\}$.
Angle brackets with subscript $\Nn$ denote additive generation.
An extension on a \emph{fixed} $H$-set $X$ keeps both its underlying
set and its $H$-action. The groupoid of lifts allows all equivariant
bijections, so changing the identification with $X$ by an element
of $\Aut_H(X)$ gives an isomorphic lift.

\section{Logical topology and coherent syntax}\label{sec:logical}

One can give two names to an element of a model without changing the element. On the space of models the names have a useful function. Each gives a local section of the family of interpretations, and equality of two names tells us where the sections agree. To recover syntax we will also need arrows relating different choices of names for the same model.

For a topological groupoid~$G$ with object space~$G_0$ and arrow space~$G_1$, write~$s,t:G_1\to G_0$ for source and target. We call~$G$ open if these maps are open. An equivariant sheaf is a local homeomorphism~$A\to G_0$ with a continuous action~$G_1\times_{s,G_0}A\to A$ carrying the fibre at~$s(g)$ to that at~$t(g)$ and satisfying the unit and composition laws. We write~$\Sh(G)$ for the category of these sheaves and continuous equivariant maps over~$G_0$.

\subsection{Names and their transport}

Fix a small pretopos $\B$ and an infinite cardinal $\kappa$ at least as large as its set of morphisms. For every $A\in\B$ choose a set $K_A$ of cardinality $\kappa$. A partially indexed model consists of an exact functor $M:\B\to\Set$ with $|M(A)|\leq\kappa$ and surjections
\[
 e_{M,A}:D_{M,A}\onto M(A),\qquad D_{M,A}\subseteq K_A.
\]
For instance, the only enumeration of~$M(0)=\varnothing$ has empty domain. We require every element that occurs to have infinitely many names. In particular, prescribing the values of finitely many names in a nonempty carrier leaves room to enumerate the entire carrier in this way. We may realize each carrier as a quotient of a subset of~$K_A$, so the indexed models form a set.

For $U\into A_1\times\cdots\times A_n$ and $i_j\in K_{A_j}$ let
\begin{align*}
 \langle U;i_1,\ldots,i_n\rangle
 =\{(M,e):\;&i_j\in D_{M,A_j}\text{ for every }j,\\
 &(e_{M,A_1}(i_1),\ldots,e_{M,A_n}(i_n))\in M(U)\}.
\end{align*}
Use these sets to generate the topology on the space~$G_0$ of indexed models. Sentences occur for~$n=0$. In one variable, the full subobject~$U=A$ tests whether the name is defined. In two variables, a diagonal tests equality of the named elements, and the graph of~$f:A\to B$ gives the open set
\[
 \{(M,e): M(f)e_{M,A}(i)=e_{M,B}(j)\},
\]
with both names required to be defined.

An arrow is a natural isomorphism between the underlying models. It can carry an element named~$i$ to one named~$j$ whether or not the two enumerations agree elsewhere. Accordingly, we generate the topology on~$G_1$ by inverse images of object opens under source and target, together with the opens
\begin{align*}
 \langle A;i\mapsto j\rangle
 =\{\,\alpha:(M,e)\cong(M',e'):\;&i\in D_{M,A},\ j\in D_{M',A},\\
 &\alpha_A(e_{M,A}(i))=e_{M',A}(j)\,\}.
\end{align*}

\begin{proposition}\label{prop:topgroupoid}
These topologies make the indexed model groupoid an open topological groupoid. For $A\in\B$, the evaluation family
\[
 \sem A=\coprod_{(M,e)}M(A)\longrightarrow G_0
\]
is an equivariant local homeomorphism, and every $f:A\to B$ induces a continuous equivariant map $\sem f:\sem A\to\sem B$.
\end{proposition}

\begin{proof}
The identity section pulls a transport condition back to an equality of names. Inversion reverses the condition. For a composite to carry~$i$ to~$k$, it suffices that the first arrow carry~$i$ to some~$j$ and the second carry~$j$ to~$k$. Such a~$j$ always exists when the composite has the required value, since the intermediate enumeration is surjective. Taking the union over~$j$ proves continuity of composition. Source and target are continuous by construction.

To see why the source map is open, fix finitely many subbasic conditions on an arrow. A source model must satisfy the source conditions. What else is required of it? Pull the finitely many named target elements back along the putative isomorphism. There is one variable in the source for each distinct sorted target name. These variables must satisfy the target formulas, with the specified transport conditions now expressed as equalities to named elements of the source.

Conversely, given witnesses in the source, use the same model as target and assign the prescribed target names to the witnesses. Extend the finite assignment to partial enumerations with infinite fibres, using the cardinal bound on the carriers. If carriers are presented as quotients of index sets, transport the structure along the resulting bijections. The required arrow is then the identity of the underlying model, up to this transport. Thus existential quantification of the new variables gives precisely the source image. It is open because existential quantification is interpreted by images in~$\mathcal B$. Inversion gives openness of the target map.

For~$i\in K_A$ let~$s_i(M,e)=e_{M,A}(i)$ on the open set~$D_{A,i}=\{(M,e):i\in D_{M,A}\}$. Give~$\sem A$ the topology generated by~$s_i(O)$ for open~$O\subseteq D_{A,i}$. The charts cover by surjectivity and agree on equality opens, so each is homeomorphic to its domain. In these charts continuity of the action amounts to openness of the transport conditions. Continuity of~$\sem f$ amounts to openness of the graph condition, and equivariance is naturality of the model isomorphisms.
\end{proof}

Evaluation now preserves finite limits, finite coproducts, images and effective quotients. In fact Proposition~\ref{prop:topgroupoid} gives continuous comparison maps, and exactness of each model makes them bijections on fibres. A continuous fibrewise bijection of local homeomorphisms is an isomorphism. This also proves preservation of complements when~$\B$ is Boolean.

\subsection{Recovering the pretopos}

Two features of this construction enter the representation theorem. The bound on the size of a model must leave enough models to detect failure of a sequent. The use of names must leave no extra parameter in the resulting invariant condition.

For the first point, take the coherent theory with sorts the objects of~$\B$, function symbols its arrows, and axioms expressing the pretopos operations. Its models in sets are exact functors. Coherent completeness gives a countermodel to any underivable coherent sequent~\cite{MakkaiReyes}. Since the language has cardinality at most~$\kappa$, downward L\"owenheim--Skolem gives such a model within our bound, retaining the offending tuple. One may code possibly empty sorts by unary predicates and maps by graphs.

To see that the family of \emph{all} these bounded models is conservative on the classifying topos, consider a proper subobject of a coherent object. Write the subobject as a union of coherent subobjects. A point outside the union must avoid every member. It can avoid any finite number of them in some model by coherent completeness, since no finite subunion covers. First-order compactness and the same cardinal reduction supply a point avoiding all of them at once. Pullback along coherent generators reduces detection of an arbitrary proper monomorphism to this case.

For the second point, prescribe a tuple of sorted names. Repetition of a name forces equality of the corresponding coordinates. Any tuple satisfying those equalities can be given the prescribed names by reindexing, just as in the proof of openness. All such enumerations and the underlying model isomorphisms occur. Consequently the orbit condition on the tuple is expressed by those equalities alone. This is parameter elimination for the indexings of~\cite[Definitions 7 and 72]{Wrigley}, as in~\cite[Proposition 73]{Wrigley}. The tuple conditions give the logical topology since coherent formulas define subobjects of finite products and geometric disjunctions give unions of opens. The representation theorem for enumerated models therefore applies~\cite[Corollary 74(2)]{Wrigley}. See also~\cite{AwodeyForssell,ForssellGeom}.

In the rest of the paper a \emph{representing groupoid for $\B$} means an open topological groupoid $\G$ with a specified equivalence
\begin{equation}\label{eq:representation}
 \Sh(\G)\simeq\Sh(\B,J_{\coh})
\end{equation}
carrying evaluation to the coherent Yoneda embedding. Since $\B$ is
already a pretopos, the coherent-topos correspondence gives
\begin{equation}\label{eq:cohreconstruction}
 \B\simeq\Coh(\Sh(\G)).
\end{equation}
Indeed the pretopos completion describing the coherent objects in~\cite[arXiv version, Section 2.1.7]{AwodeyForssell} leaves~$\B$ unchanged.

Over an object~$A\in\B$, local syntax is the slice~$\B/A$. Pullback preserves the pretopos structure and regular epimorphisms are effective descent morphisms. Thus~$A\mapsto\B/A$ is a stack for finite coherent covers~\cite[Proposition 3.2.1]{Breiner}. For our question the issue arises already over the original base. We can keep every indexed model while deleting precisely those arrows that allowed us to change names.

\section{Lifting criteria for quotients and maps}\label{sec:restriction}

Let~$H\subseteq G$ be a wide subgroupoid with the same topological space~$S$ of objects and the subspace topology on arrows. We assume that both groupoids are open, meaning their source and target maps are open. The arrow space~$H_1$ need not be open in~$G_1$. Write
\[
 \mathcal E=\Sh(G),\qquad \mathcal F=\Sh(H),\qquad
 R=\Res_H^G:\mathcal E\longrightarrow\mathcal F.
\]
The sheaves~$A$ and~$RA$ have exactly the same local sections over~$S$. The difference lies in the conditions these sections must satisfy to define an equivariant map.

\begin{proposition}\label{prop:restriction-exact}
Restriction $R$ is faithful and conservative, preserves finite limits
and all small colimits, and reflects epimorphisms and monomorphisms.
It is the inverse-image part of a surjective geometric morphism
$\mathcal F\to\mathcal E$.
\end{proposition}

\begin{proof}
The underlying sheaf map determines a morphism, and the inverse of an invertible underlying map is equivariant if the map itself is. This proves faithfulness and conservativity.

For either groupoid, compute finite limits and small colimits in~$\Sh(S)$. Inverse image along source and target preserves both operations, so the given actions induce the required action on the result. It follows that restriction preserves both operations as well. In particular one can compute the image of a map on underlying sheaves by taking its kernel pair and coequalizing it. Since the forgetful functor reflects isomorphisms, the image factorization detects both monomorphisms and epimorphisms. We shall often use the resulting description of an epimorphism as a map surjective on every fibre, the fibres being the stalks of the underlying sheaf.

The geometric morphism induced by the inclusion of open topological groupoids has inverse image~$R$~\cite[Section~2.1]{ForssellSubgroupoids}. Conservativity makes it surjective.
\end{proof}

For comparison, restriction to a replete full subgroupoid can remove models and hence impose new axioms~\cite{ForssellSubgroupoids}. Here every represented model remains. We can gain new subobjects because an open subset of a sheaf can be preserved by the remaining arrows alone. To decide which of these subobjects come from the original syntax we also need a finiteness condition.

\begin{definition}
An object $C$ of a Grothendieck topos is \emph{compact} if every jointly
epimorphic family with codomain $C$ has a finite jointly epimorphic
subfamily.  A compact object~$C$ is coherent if for every map~$D\to C$ from a compact object the kernel pair~$D\times_C D$ is compact. A topos is coherent if it has a generating set of compact objects closed under finite limits~\cite[arXiv version, Section 2.1.7]{AwodeyForssell}.

For a subobject~$U\hookrightarrow RA$, say that~$U$ is
\emph{$G$-invariant} if its underlying open subset of the \emph{given}
$G$-sheaf $A$ is invariant under every arrow of $G$.
\end{definition}

\begin{lemma}\label{lem:subobject-lift}
An $H$-subobject $U\hookrightarrow RA$ is the restriction of a
$G$-subobject of $A$ if and only if $U$ is $G$-invariant.  The
$G$-subobject, when it exists, is unique as a subobject of $A$.
Moreover, if $RX$ is compact, then $X$ is compact.
\end{lemma}

\begin{proof}
A monomorphism of local homeomorphisms identifies its domain with an open subset of the codomain. Equivariance makes this subset invariant. Conversely, on an invariant open subset of~$A$ the action of~$G$ restricts continuously and is forced by equivariance of the inclusion. This proves existence and uniqueness in the first assertion.

A cover of~$X$ restricts to a cover of~$RX$. If~$RX$ is compact, finitely many members cover after restriction. Apply Proposition~\ref{prop:restriction-exact} to the map from their coproduct. It is already an epimorphism before restriction.
\end{proof}

\subsection{The choice of a presentation}

Assume henceforth in this section that~$\mathcal E$ is coherent and identify its full subcategory of coherent objects with a small pretopos~$\mathcal B$. For the groupoid of Section~\ref{sec:logical} this follows from~\eqref{eq:representation} and~\eqref{eq:cohreconstruction}. We write~$A$ both for an object of~$\mathcal B$ and for its realization.

If a quotient map~$p:RA\onto X$ is to be equivariant, there is no choice of action on~$X$. For~$x=p(a)$ over~$s(g)$ we must put~$gx=p(ga)$. The only ambiguity lies in the representative~$a$. It can therefore be tested in~$A\times A$, where the action is known.

\begin{theorem}[Lifting a presented quotient]\label{thm:kernel-lifting}
Let $A\in\mathcal E$, and let
\[
 p:RA\twoheadrightarrow X
\]
be an epimorphism in $\mathcal F$.  Regard its kernel pair as the
$H$-subobject
\[
 K_p=RA\times_X RA\hookrightarrow R(A\times A).
\]
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are a $G$-sheaf $\overline X$, an isomorphism
      $\theta:R\overline X\xrightarrow{\sim}X$, and a $G$-equivariant
      epimorphism $\overline p:A\twoheadrightarrow\overline X$ such
      that $\theta R\overline p=p$.
\item $K_p$ is $G$-invariant.
\end{enumerate}
Such a lift of the presented quotient is unique up to a unique
isomorphism respecting $\overline p$ and $\theta$.  If $A$ is coherent,
then the lift $\overline X$ is coherent if and only if the lifted
$G$-subobject $\overline K_p\hookrightarrow A\times A$ is compact.
\end{theorem}

\begin{proof}
Equivariance of a lift implies that~$p(a)=p(a')$ entails~$p(ga)=p(ga')$. This is precisely invariance of~$K_p$. Conversely, suppose this implication holds. By Lemma~\ref{lem:subobject-lift} the relation has a unique lift~$\overline K_p$ as a subobject of~$A\times A$. Reflexivity, symmetry and transitivity hold on underlying sheaves and hence in~$\mathcal E$. Take the effective quotient
\[
 \overline p:A\twoheadrightarrow A/\overline K_p=\overline X.
\]
Its action is continuous by construction. Upon restriction we have two effective quotients of~$K_p$, so there is a unique comparison~$\theta:R\overline X\xrightarrow{\sim}X$ commuting with the maps from~$RA$. Likewise any two lifts are quotients of the same relation on~$A$ and admit a unique isomorphism under~$A$. After restriction, cancellation of the epimorphism from~$RA$ shows that this isomorphism respects the comparisons to~$X$.

Now let~$A$ be coherent. If~$\overline X$ is coherent, its kernel pair~$\overline K_p=A\times_{\overline X}A$ is coherent by finite limits, hence compact. For the converse observe that a compact subobject~$U$ of a coherent object~$C$ is coherent. Given a compact~$D$ mapping to~$U$, one has~$D\times_U D=D\times_C D$ since~$U\into C$ is monic. Coherence of~$C$ makes this common kernel pair compact. Apply this observation with~$C=A\times A$. If~$\overline K_p$ is compact, its quotient is thus a quotient by a coherent equivalence relation and belongs to~$\mathcal B$.
\end{proof}

If we are given only~$X$, the epimorphism~$p$ is at our disposal. To ask whether~$X$ comes from the original syntax, we should allow all presentations whose sources come from that syntax.

\begin{definition}\label{def:coherent-restriction}
We call the restriction \emph{coherent} when $\mathcal F$ is a coherent
topos and $R$ sends coherent objects of $\mathcal E$ to coherent
objects of $\mathcal F$.  In this case put
\[
 \mathcal C_H=\Coh(\mathcal F).
\]
A \emph{finite source atlas} of $X\in\mathcal C_H$ is a finite jointly
regular-epimorphic family $\{RA_i\to X\}_{i=1}^n$ with $A_i\in\mathcal B$.
Equivalently, it is an epimorphism $RA\twoheadrightarrow X$ with
$A=\coprod_i A_i\in\mathcal B$.
\end{definition}

Membership in~$\mathcal C_H$ is intrinsic to the target topos. Even the existence of a finite source atlas is an additional condition. Once we find one, coherence in the target will supply the compactness needed in the source.

\begin{theorem}[Coherent image recognition]\label{thm:coherent-image}
Assume that restriction is coherent.  For $X\in\mathcal C_H$, the
following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X\cong RB$ for some $B\in\mathcal B$.
\item $X$ admits a finite source atlas $p:RA\twoheadrightarrow X$
      whose kernel pair is $G$-invariant in $R(A\times A)$.
\end{enumerate}
For a specified finite source atlas, $G$-invariance of the kernel is
equivalent to the existence of a coherent lift making that atlas
$G$-equivariant.
\end{theorem}

\begin{proof}
If~$X\cong RB$, the isomorphism itself is an atlas with invariant diagonal kernel.

For any given finite source atlas,~$RA$ and~$X$ are coherent in~$\mathcal F$. Their kernel pair~$K_p$ is likewise coherent, hence compact. When~$K_p$ is invariant, Lemma~\ref{lem:subobject-lift} first lifts it to~$\overline K_p\hookrightarrow A\times A$ and then gives compactness of that lift. Theorem~\ref{thm:kernel-lifting} now supplies the coherent quotient~$B=A/\overline K_p$ and the isomorphism~$RB\cong X$ under~$RA$. The same theorem gives necessity for a specified atlas.
\end{proof}

\subsection{Graphs on representatives}

A map between restrictions has a graph in a product with a known action. There is a slight simplification here. Once the graph is invariant, the map itself belongs to the full subcategory of coherent objects, with no further compactness test.

\begin{proposition}[Subobjects and maps]\label{prop:subobjects-maps}
Assume that restriction is coherent.  Let $A,B\in\mathcal B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A coherent $H$-subobject $U\hookrightarrow RA$ is the
      restriction of a subobject in $\mathcal B$ if and only if it is
      $G$-invariant.
\item An $H$-equivariant map $u:RA\to RB$ is the restriction of a
      morphism in $\mathcal B$ if and only if its graph is
      $G$-invariant in $R(A\times B)$.
\end{enumerate}
The assertion about maps does not require coherence of restriction.
\end{proposition}

\begin{proof}
For~\textup{(i)}, Lemma~\ref{lem:subobject-lift} lifts an invariant subobject and reflects its compactness. As in the proof of Theorem~\ref{thm:kernel-lifting}, the resulting compact subobject of~$A$ is coherent. Conversely, a subobject in~$\mathcal B$ restricts to a coherent subobject and retains invariance under~$G$.

For~\textup{(ii)}, the translate of~$(a,u(a))$ lies in the graph precisely when~$u(g\cdot a)=g\cdot u(a)$. For all compatible~$g,a$, these equations express exactly that~$u$ is a morphism of~$\mathcal E$, hence of its full subcategory~$\mathcal B$.
\end{proof}

When both objects are quotients, a function need not select a preferred representative of its value. Pulling back its graph retains all representatives and gives a relation to which we can apply the same test.

\begin{theorem}[Maps between quotient presentations]\label{thm:graph-lifting}
Let $p:RA\twoheadrightarrow X$ and $q:RB\twoheadrightarrow Y$ be
presentations with $G$-invariant kernels, and write
$\overline p:A\twoheadrightarrow\overline X$ and
$\overline q:B\twoheadrightarrow\overline Y$ for their lifts.
For an $H$-equivariant map $u:X\to Y$, form
\[
 T_u=\{(a,b):u(p(a))=q(b)\}
       \hookrightarrow R(A\times B).
\]
Then $u$ lifts to a map $\overline X\to\overline Y$ if and only if
$T_u$ is $G$-invariant. Such a lift is unique. If restriction is coherent,
$A,B\in\mathcal B$, and $X,Y\in\mathcal C_H$, then a $G$-invariant
$T_u$ is itself the restriction of a coherent subobject of $A\times B$.
\end{theorem}

\begin{proof}
For a lifted map, pulling its graph back along~$\overline p\times\overline q$ gives the required invariant relation. Conversely take~$x=p(a)$ and choose~$b$ with~$q(b)=u(x)$. Both choices can be made in the fibre at~$s(g)$. Invariance carries~$(a,b)$ to another pair in~$T_u$, so
\[
 u(g\cdot x)=u(p(g\cdot a))
 =q(g\cdot b)=g\cdot u(x).
\]
Thus~$u$ is equivariant for the lifted actions. Faithfulness gives uniqueness. Under the coherence hypotheses,~$T_u$ is a finite limit of coherent objects in~$\mathcal F$. Its invariant lift is compact by Lemma~\ref{lem:subobject-lift}, hence coherent in~$A\times B$.
\end{proof}

It is instructive to let the arrow condition become vacuous and see what remains of the test.

\begin{example}[The compactness condition]\label{ex:compactness}
Let~$S$ be Cantor space and take~$G=H$ to be its identity groupoid. A nonclosed open set~$U\subseteq S$ gives an invariant subobject of~$1$ which cannot be coherent. Indeed a compact subset of~$S$ is closed.

This happens even though~$\Sh(S)$ is coherent and its coherent objects form a Boolean pretopos. The clopen subsets give compact generators closed under finite intersections. A coherent object is covered by finitely many such charts, and by coherence the overlap of any two charts is compact, hence clopen in each. In particular the relative diagonal has a complement. A coherent subobject similarly meets each chart in a clopen subset, so its complement is covered by finitely many compact charts and is itself coherent.

In~$2=1\amalg1$ identify the two sections exactly over~$U$. The open equivalence relation so obtained has~$U$ as an off-diagonal component and cannot be coherent. Its quotient exists in~$\Sh(S)$. By Theorem~\ref{thm:kernel-lifting}, coherence of the quotient would require compactness of this kernel pair, which the off-diagonal component excludes.
\end{example}

\subsection{Equivariance on a dense set of arrows}

The equivariance condition on a map is an equality. If the locus of this equality is closed, we can test it on a dense set of arrows. The relevant separation condition is relative to~$S$. An object~$B$ of a topos is decidable if its diagonal has a complement. For an equivariant sheaf this means that the relative diagonal in the total space is both open and closed.

\begin{lemma}[Density and decidable targets]\label{lem:dense-arrows}
Suppose that $H_1$ is dense in $G_1$.  If $A,B\in\Sh(G)$ and $B$ is
decidable, every $H$-equivariant map $u:RA\to RB$ is $G$-equivariant.
Consequently restriction is fully faithful on any full subcategory of
decidable $G$-sheaves.
\end{lemma}

\begin{proof}
Compare the two continuous maps on~$G_1\times_{s,S}A$ given by
\[
 (g,a)\longmapsto u(g\cdot a),\qquad
 (g,a)\longmapsto g\cdot u(a).
\]
Both values lie over~$t(g)$, so the equalizer is closed by decidability of~$B$. It contains~$H_1\times_{s,S}A$. To see that the latter is dense, project to~$G_1$. The projection is a local homeomorphism by base change from~$A\to S$. Thus every nonempty open subset projects onto a nonempty open set, which meets~$H_1$. The two maps agree everywhere. Faithfulness follows from Proposition~\ref{prop:restriction-exact}.
\end{proof}

A kernel pair with a complement is itself specified by a map, its characteristic map to the two-point object. This permits a second application of the lemma.

\begin{corollary}[Recognition under dense restriction]\label{cor:dense-recognition}
Suppose that $\mathcal B=\Coh(\mathcal E)$ is Boolean, restriction
is coherent, and the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_1$ is dense in $G_1$.
\item $\mathcal C_H=\Coh(\mathcal F)$ is a Boolean pretopos.
\item every object of $\mathcal C_H$ admits a finite source atlas.
\end{enumerate}
Then restriction induces an equivalence of pretoposes
\[
 R:\mathcal B\xrightarrow{\sim}\mathcal C_H.
\]
\end{corollary}

\begin{proof}
Booleanity of~$\mathcal B$ makes its objects decidable, so Lemma~\ref{lem:dense-arrows} gives full faithfulness. To lift~$X\in\mathcal C_H$, choose a finite source atlas~$p:RA\twoheadrightarrow X$. This time we use Booleanity of~$\mathcal C_H$. The coherent subobject~$K_p$ of~$R(A\times A)$ has a coherent complement. The resulting coproduct decomposition is preserved in~$\mathcal F$, giving the characteristic map
\[
 \chi_{K_p}:R(A\times A)\longrightarrow 1\amalg1=R(1\amalg1).
\]
Its target is decidable. By Lemma~\ref{lem:dense-arrows} the map is~$G$-equivariant, hence the kernel is invariant. Coherent image recognition gives~$B\in\mathcal B$ with~$RB\cong X$. Exactness follows from Proposition~\ref{prop:restriction-exact}.
\end{proof}

How restrictive is the hypothesis on atlases? Example~\ref{ex:red-blue} will exhibit a coherent restriction for which it fails. There the subgroup is closed and proper, so density fails as well. To examine these conditions separately we pass to groupoids with one object.

\section{Continuous group actions}\label{sec:continuous}

An equivariant sheaf over a point is a discrete set with a continuous action. In this case compactness counts orbits, and the existence of a map between two orbits is a question about their stabilizers. We shall use the distinction between counting orbits and specifying maps on them twice, first for the stabilizer of a point and then for the stabilizer of a partition.

\subsection{Orbits and double cosets}

For a topological group $G$, let $\Cont(G)$ be the topos of continuous
actions on discrete sets.  A transitive object is $G/U$ for an open
subgroup $U$.  Call an action \emph{finitary} if it has finitely many
orbits.  In this section $G$ is Hausdorff and non-Archimedean, meaning that open subgroups form a neighbourhood basis at the identity, and satisfies
\[
 |U\backslash G/V|<\infty
 \quad\text{for all open subgroups }U,V\leq G.
 \tag{RP}\label{eq:RP}
\]
This is Roelcke precompactness in the non-Archimedean setting. To see why it holds for an oligomorphic permutation group, recall that there are only finitely many orbits of tuples of each length. A pair of tuples is itself a tuple. Counting orbits of pairs in the product of two prescribed orbits gives~\eqref{eq:RP} for pointwise stabilizers, then for all open subgroups~\cite{Tsankov}. For the corresponding criterion on the topos see~\cite[arXiv version, Remark 2.1.15]{AwodeyForssell}.

\begin{proposition}\label{prop:finite-orbit-coherent}
The topos $\Cont(G)$ is coherent, and its coherent objects are exactly
the finitary continuous $G$-sets.  They form a Boolean pretopos,
denoted $\mathcal B_G$.
\end{proposition}

\begin{proof}
Cover an action by its orbits. Compactness gives finitely many of them. Conversely, in any cover a member meeting an orbit covers the whole orbit. Thus one member per orbit suffices.

For coherence we must still consider pairs of elements. Move the first coordinate of a point of~$(G/U)\times(G/V)$ to~$U$. The residual freedom is the action of~$U$ on the second coordinate, giving the decomposition
\[
 (G/U)\times(G/V)
 \cong\coprod_{[g]\in U\backslash G/V}
       G/(U\cap gVg^{-1}).
\]
By~\eqref{eq:RP} the right hand side has finitely many orbits. Hence compact objects are closed under finite products and, being unions of finitely many orbits, under subobjects as well. In particular they are closed under pullback, so each is coherent. Transitive actions give a set of generators. This proves coherence of the topos. Finite coproducts and quotients preserve finiteness of the orbit count, and every union of orbits has an invariant complement. These are the remaining assertions about~$\mathcal B_G$.
\end{proof}

Restriction can divide a single orbit into several. We need to know how many pieces occur and whether the subgroup itself still satisfies~\eqref{eq:RP}. The same count answers both questions.

\begin{theorem}[Double-coset criterion for coherent restriction]
\label{thm:double-coset-coherence}
Let $H\leq G$ have the subspace topology.  The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item restriction $\Cont(G)\to\Cont(H)$ is coherent.
\item $H\backslash G/U$ is finite for every open subgroup $U\leq G$.
\end{enumerate}
Under these conditions $H$ also satisfies~\eqref{eq:RP}.  For every
open $U\leq G$ there is an orbit decomposition
\[
 \Res_H^G(G/U)
 \cong\coprod_{[g]\in H\backslash G/U}
             H/(H\cap gUg^{-1}).
 \tag{*}\label{eq:double-coset-restriction}
\]
In particular, every open subgroup $H\leq G$ gives a coherent
restriction.  For an open subgroup of finite index $d$, the number
of summands in~\eqref{eq:double-coset-restriction} is at most $d$.
\end{theorem}

\begin{proof}
The orbit through~$gU$ has stabilizer~$H\cap gUg^{-1}$, which gives~\eqref{eq:double-coset-restriction}. If restriction is coherent,~$G/U$ remains compact and so has finitely many~$H$-orbits. The argument characterizing compact actions by their orbits used no hypothesis on double cosets.

Assume~\textup{(ii)}. To prove the corresponding finiteness \emph{inside}~$H$, take open subgroups~$V,W\leq H$. By the subspace topology choose open subgroups~$U,U'\leq G$ with~$H\cap U\subseteq V$ and~$H\cap U'\subseteq W$. The product~$(G/U)\times(G/U')$ has finitely many~$G$-orbits by~\eqref{eq:RP}, each with finitely many~$H$-orbits by~\textup{(ii)}. Inside this product take
\[
 H/(H\cap U)\times H/(H\cap U')
\]
with its diagonal~$H$-action. It maps onto~$(H/V)\times(H/W)$, so the latter also has finitely many orbits. They are indexed by~$V\backslash H/W$. Thus Proposition~\ref{prop:finite-orbit-coherent} applies to~$H$, and~\eqref{eq:double-coset-restriction} gives preservation of finitary objects.

If $H$ is open, condition (ii) is a special case of~\eqref{eq:RP}.
The index bound follows from the surjection
$H\backslash G\twoheadrightarrow H\backslash G/U$.
\end{proof}

A predicate on~$G/U$ can now choose its truth value separately on each of the~$d_U=|H\backslash G/U|$ orbits. Thus
\[
 |\Sub_G(G/U)|=2,\qquad
 |\Sub_H(\Res_H^G(G/U))|=2^{d_U}.
\]
For~$A=\coprod_{i=1}^r G/U_i$ the independent choices give~$2^r$ and~$2^{\sum_i d_{U_i}}$ predicates respectively.

For a map to a transitive target~$H/V$ the choices are still independent, but some orbits may admit no choice at all. In particular a map on the orbit of~$U$ alone need not give a map from the restriction of~$G/U$.

\begin{corollary}[Atlases for transitive actions]\label{cor:atlas-stabilizers}
Assume restriction is coherent and~$V$ is open in~$H$. The action~$H/V$ has a finite source atlas if and only if there is an open subgroup~$U\leq G$ such that
\begin{equation*}
 \text{for every }g\in G\text{ there is }h\in H
 \text{ with } H\cap gUg^{-1}\subseteq hVh^{-1}\,.
\end{equation*}
\end{corollary}
\begin{proof}
Take a transitive~$G$-summand~$G/U$ in the source of an atlas. There is one since the target is nonempty. Its point~$gU$ must map to a coset~$hV$ fixed by~$H\cap gUg^{-1}$, which is exactly the stated inclusion. Conversely, choose such a coset for one representative of each orbit in~\eqref{eq:double-coset-restriction}. The inclusion makes extension by equivariance well-defined on that orbit. The resulting map on the whole restriction is surjective since its image is nonempty and~$H/V$ is transitive.
\end{proof}

\subsection{Density and fullness of restriction}

If restriction is full, even the two-valued predicates on a transitive~$G$-set must remain constant. This already determines how much of the group can be omitted.

\begin{theorem}[Fullness and density]\label{thm:group-density}
For a subgroup $H\leq G$ with its subspace topology, restriction
$\mathcal B_G\to\Cont(H)$ is full if and only if $H$ is dense in $G$.
If $H$ is dense, restriction induces an equivalence
\[
 \Cont(G)\simeq\Cont(H)
\]
and hence an equivalence of the finitary subcategories.
\end{theorem}

\begin{proof}
If~$H$ is dense, the equation~$u(gx)=gu(x)$ for fixed~$x$ holds on a dense set of~$g$ and is closed in~$g$ by discreteness of the target. This proves fullness for all continuous actions, also a consequence of Lemma~\ref{lem:dense-arrows}.

If~$g\notin\overline H$, choose an open subgroup~$U$ with~$gU\cap H=\varnothing$. Then~$gU$ and~$U$ lie in different~$H$-orbits. The characteristic map
\[
 \Res_H^G(G/U)\longrightarrow 2
\]
of~$HU/U$ is~$H$-equivariant and nonconstant, hence cannot be~$G$-equivariant. Both the transitive source before restriction and the trivial two-point target belong to~$\mathcal B_G$.

For a dense~$H$ one can also recover a transitive~$H$-set~$H/V$ by taking the closure of its open stabilizer. Indeed, choose an open identity neighbourhood~$O$ in~$G$ with~$H\cap O\subseteq V$. Density gives~$O\subseteq L=\overline V$, so~$L$ is open. Since~$V$ is closed in~$H$, we have~$H\cap L=V$. Every open coset of~$L$ meets~$H$, giving
\[
 H/V\xrightarrow{\sim}\Res_H^G(G/L),\qquad hV\longmapsto hL.
\]
Coproducts lift arbitrary actions. Along with faithfulness and fullness this gives an equivalence, preserving and reflecting the decomposition into orbits.
\end{proof}

\subsection{Naming one element in an infinite pure set}
\label{pe:subsection}

A finitary action may have infinitely many points. This is essential even for the theory~$T_\infty$ of an infinite set in the language of equality. Take a countably infinite model~$\Omega$ and give
\[
 G=\Sym(\Omega)
\]
the topology of pointwise convergence. Fix $a\in\Omega$ and put
$H=G_a$. Naming $a$ replaces $G$ by the open point stabilizer $H$.
Both groups are oligomorphic. In fact the orbits of finite tuples are given by equality patterns, allowing equality to the constant~$a$ in the second case.

This description identifies the parameter-free definable imaginaries of~$T_\infty$ with the finitary continuous~$G$-sets. Definable sets in each real context are unions of finitely many tuple orbits, and finite sums and quotients preserve finiteness of the orbit count. Conversely, an open subgroup~$U\le G$ contains the pointwise stabilizer of a finite tuple~$\bar b$. The resulting map from~$G\bar b$ onto~$G/U$ has invariant kernel. Its kernel is a union of equality patterns on pairs of tuples and is therefore parameter-free definable. Taking this imaginary quotient and then finite coproducts realizes every finitary action. Applying the same argument to graphs on representatives gives all equivariant maps. With the constant~$a$ added, patterns including~$a$ give the analogous description for~$H$.

Consider the transitive~$H$-set
\[
 X=\Omega\setminus\{a\},
\]
defined by~$x\ne a$. As a subset it fails the invariance test as soon as a permutation moves~$a$. Might a different presentation remove the parameter?

\begin{proposition}\label{pe:proposition}
The following assertions hold.
\begin{enumerate}
\item The given $H$-action on $X$ has no extension to an action of
      $G$, even if continuity of the proposed extension is omitted.
      In particular, $X$ is not isomorphic to the restriction of any
      parameter-free definable-imaginary object of $T_\infty$.
\item The~$H$-set~$1\amalg X$ extends to~$G$ and is isomorphic to
      the restriction of the natural action on $\Omega$.
\item Let
      \[
       A=\{(x,y)\in\Omega^2:x\ne y\}.
      \]
      The map
      \[
       p:\Res_H^G A\longrightarrow X,\qquad
       p(x,y)=
       \begin{cases}
          x,&x\ne a,\\
          y,&x=a,
       \end{cases}
      \]
      is an $H$-equivariant epimorphism from a coherent source object.
      It is a one-chart finite source atlas, and its kernel relation
      is not $G$-invariant.
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose a homomorphism
\[
 \alpha:G\longrightarrow\Sym(X)
\]
extends the natural action of $H$. Fix $b\in X$ and let
\[
 K=G_{a,b}=\Sym(\Omega\setminus\{a,b\}),
 \qquad t=(a\ b).
\]
Since~$t$ commutes with~$K$, we can determine~$\alpha(t)$ from the action we already know. The unique fixed point of~$K$ on~$X$ is~$b$, which any commuting permutation must fix. On the complement~$K$ induces the full symmetric group. Its centralizer is trivial, for if a permutation carries~$y$ to~$z\ne y$, a transposition fixing~$y$ and moving~$z$ fails to commute with it. Hence~$\alpha(t)=1$.

This holds for every~$b\ne a$. Applying~$\alpha$ to both sides of the identity
\[
 (b\ c)=(a\ b)(a\ c)(a\ b),
\]
we obtain~$\alpha((b\ c))=1$ for distinct~$b,c\in X$. The transposition on the left belongs to~$H$ and acts nontrivially on~$X$. This contradiction also excludes a lift up to isomorphism, since any such isomorphism would transport an action to~$X$.

Adjoining one fixed point gives a bijection
\[
 1\amalg X\longrightarrow\Omega,
 \qquad *\longmapsto a,\quad x\longmapsto x,
\]
which is~$H$-equivariant and transports the continuous action of~$G$ to~$1\amalg X$. A permutation moving~$a$ carries the added point into the other~$H$-orbit.

It remains to examine the atlas. The ordered distinct pairs form one~$G$-orbit, hence a coherent object~$A$. Under~$H$ there are three orbits, distinguished by whether~$a$ is first, second, or absent. The rule for~$p$ always selects an entry different from~$a$, commutes with~$H$ and attains each~$b\in X$ at~$(a,b)$. Its graph is
\[
 (x\ne y)\wedge
 \bigl((x\ne a\wedge z=x)\vee(x=a\wedge z=y)\bigr),
\]
so the map is definable over~$a$. To see the failure of kernel invariance, start with~$(a,b)$ and~$(b,c)$ for pairwise distinct~$a,b,c$. Both map to~$b$. Applying~$g=(a\ b)$ gives~$(b,a)$ and~$(a,c)$, whose images are~$b$ and~$c$ respectively.
\end{proof}

The last calculation rules out this particular atlas. The centralizer calculation, by Theorem~\ref{thm:kernel-lifting}, rules out \emph{every} presentation with invariant kernel. The fact that adding one fixed point changes the answer is related to the failure of normality of~$H$. The two~$H$-orbits in~$\Omega$ have different sizes, yet a single~$G$-orbit contains them both.

\subsection{A coherent object without a source atlas}

In the preceding atlas at least one entry of a distinct pair always lay outside the exceptional set~$\{a\}$. Replace that singleton by an infinite set. Now even a tuple of arbitrarily large finite length can have all its entries in the exceptional set.

\begin{example}[An infinite partition]\label{ex:red-blue}
Let $\Omega$ be countably infinite, write
$\Omega=P\amalg Q$ with both pieces infinite, and take
\[
 G=\Sym(\Omega),\qquad H=\Sym(P)\times\Sym(Q)
\]
with pointwise-convergence topologies.  Both groups are
oligomorphic.  The inclusion is closed, and restriction is
coherent.  Nevertheless, the transitive continuous $H$-set $P$
admits no morphism from the restriction of any nonempty
continuous $G$-set.  In particular it admits no finite source
atlas, although it is a coherent subobject of
$\Res_H^G\Omega$.
\end{example}

\begin{proof}
A permutation failing to preserve the partition as a pair of named pieces does so at an individual point, an open condition. Thus~$H$ is closed. An orbit of~$G$ on~$\Omega^n$ is given by an equality pattern. To specify an~$H$-orbit one adds a choice of~$P$ or~$Q$ for each block of that pattern. There are finitely many choices for each~$n$.

Given open~$U\leq G$, take a finite~$F\subseteq\Omega$ with pointwise stabilizer~$G_{(F)}\subseteq U$. The injections~$F\hookrightarrow\Omega$ form the orbit~$G/G_{(F)}$. Its finitely many~$H$-orbits map onto the orbits in~$G/U$, proving coherence of restriction by Theorem~\ref{thm:double-coset-coherence}.

For a map~$u:\Res_H^G(G/U)\to P$ we must in particular specify~$u(gU)$ when~$gF\subseteq Q$. Such a~$g$ exists since~$Q$ is infinite. But then
\[
 \Sym(P)\subseteq H\cap G_{(gF)}
            \subseteq H\cap gUg^{-1}.
\]
Hence every permutation of~$P$ would fix~$u(gU)$. This is impossible. Any nonempty continuous~$G$-set contains an orbit~$G/U$, ruling out a map from its restriction as well. Yet~$P$ is a transitive~$H$-invariant subset of~$\Omega$ and hence a coherent subobject.
\end{proof}

Thus finite orbit counts alone do not imply the atlas condition in Corollary~\ref{cor:dense-recognition}. A subobject of a restricted object may admit no presentation as a quotient of one.

\subsection{Atlases for profinite groups}

For profinite~$G$ the open subgroups have finite index, so~$\mathcal B_G=\Fin^G$ and Theorem~\ref{thm:group-density} tests fullness on finite actions. Moreover the identity has a neighbourhood basis of open \emph{normal} subgroups. This lets us satisfy the stabilizer condition for all cosets at once.

\begin{proposition}[Finite quotients in the profinite case]
\label{prop:profinite-atlas}
Let $G$ be profinite and $H\leq G$ have the subspace topology.
Every finite continuous $H$-set has a finite source atlas from a
finite continuous $G$-set.  If $H$ is dense, every such action
extends uniquely to a continuous action of $G$ on the same set.
In general, an action $\rho:H\to\Sym(X)$ on a finite set extends
to $G$ if and only if there is an open normal subgroup $N\triangleleft G$
such that
\[
 H\cap N\subseteq\ker\rho
\]
and the resulting action of $HN/N\leq G/N$ on $X$ extends to $G/N$.
\end{proposition}

\begin{proof}
The kernel of~$\rho$ is open in~$H$ since~$X$ is finite. Choose an open normal~$N\triangleleft G$ with~$H\cap N\subseteq\ker\rho$. All points of~$G/N$ have the same~$H$-stabilizer~$H\cap N$, and each~$H$-orbit in~$G/N$ is a regular orbit of~$Q=HN/N$. To cover an orbit in~$X$, take one copy of~$G/N$ and map each of its regular~$Q$-orbits onto that orbit by choosing the image of a single point. The coproduct over the orbits of~$X$ gives the atlas, empty when~$X$ is empty.

If~$H$ is dense,~$Q=G/N$ and the factorization of~$\rho$ already gives an extension. Two continuous extensions agree on the dense subgroup and hence coincide. For arbitrary~$H$, any extension has an open normal kernel, which serves as~$N$ in the criterion. Conversely an extension from~$Q$ to~$G/N$ inflates to the required action.
\end{proof}

\section{Coinduction and the choice of a quotient}\label{sec:coinduction}

The preceding proof constructs an atlas by choosing images of orbit representatives. An open subgroup of finite index admits a canonical construction. It is worth asking whether this particular epimorphism has invariant kernel whenever the object lifts.

Let~$H$ be open of finite index~$d$ in a topological group~$G$ and let~$X$ be a finite continuous left~$H$-set. If the action extends, the orbit map of any~$x\in X$ must be an~$H$-equivariant function on~$G$. Collect all candidates in the coinduced set
\[
 Z=\Coind_H^G(X)
 =\{f:G\to X:f(hg)=h\cdot f(g)\text{ for }h\in H,g\in G\},
\]
with left $G$-action
\[
 (g\cdot f)(t)=f(tg).
\]
On each open coset~$Ht$ the value at~$ht$ varies continuously with~$h$, being the translate of~$f(t)$. To recover the proposed starting point of an orbit map use the~$H$-equivariant evaluation
\[
 \varepsilon:\Res_H^G Z\longrightarrow X,
 \qquad f\longmapsto f(1).
\]

\begin{proposition}\label{prop:finite-coinduction}
The $G$-set $Z$ is finite and continuous, with $|Z|=|X|^d$, and
$\varepsilon$ is surjective.  Continuous $G$-actions on the
\emph{fixed} set $X$ extending its given $H$-action correspond
bijectively to $G$-invariant subsets $C\subseteq Z$ for which
\[
 \varepsilon|_C:\Res_H^G C\xrightarrow{\sim}X
\]
is an isomorphism.  The action of $\Aut_H(X)$ by conjugation on
extensions corresponds to its action on such subsets by
\[
 (a_*f)(t)=a(f(t)).
\]
Consequently, isomorphism classes of extensions are the
$\Aut_H(X)$-orbits of these subsets.
\end{proposition}

\begin{proof}
Choose representatives~$t_1=1,t_2,\ldots,t_d$ for~$H\backslash G$. The~$d$ values~$f(t_i)$ can be chosen independently. Thus~$|Z|=|X|^d$ and evaluation is surjective, including when both sets are empty. For each~$f$ the open subgroup
\[
 \bigcap_{i=1}^d t_i^{-1}H_{f(t_i)}t_i
\]
fixes every one of these coordinates under right translation and hence fixes~$f$. The action on~$Z$ is therefore continuous.

An extension~$\rho$ realizes the proposed orbit maps by
\[
 s_\rho:X\longrightarrow Z,
 \qquad s_\rho(x)(t)=\rho(t)x.
\]
Indeed~$s_\rho(x)(ht)=h\cdot s_\rho(x)(t)$, and right translation by~$g$ gives~$s_\rho(\rho(g)x)$. Evaluation returns~$x$. Consequently the image~$C_\rho$ is invariant and~$\varepsilon|_{C_\rho}$ is an isomorphism of~$H$-sets.

Conversely transport the continuous action on~$C$ across~$\varepsilon|_C$. It extends the prescribed action since evaluation commutes with~$H$. For~$x=f(1)$ with~$f\in C$ it satisfies
\[
 \rho(t)x=\varepsilon(t\cdot f)=f(t).
\]
Thus~$f$ is indeed the orbit map at~$x$, and the two constructions are inverse.

Postcomposition by~$a\in\Aut_H(X)$ preserves the defining condition on~$Z$ and commutes with right translation. For~$\rho'=a\rho a^{-1}$ we have
\[
 s_{\rho'}(a x)=a_*s_\rho(x).
\]
Taking images gives~$C_{\rho'}=a_*C_\rho$, as required.
\end{proof}

The freedom to choose an invariant subset matters. On the entire coinduced set, invariance of the kernel would force the first coordinate to determine every other coordinate.

\begin{proposition}[The kernel of evaluation]
\label{prop:evaluation-kernel}
If $d>1$ and $|X|>1$, the kernel pair of the canonical evaluation
$\varepsilon:\Res_H^G Z\twoheadrightarrow X$ is not
$G$-invariant, even when $X$ admits a $G$-extension.
More generally, its kernel is $G$-invariant if and only if
$\varepsilon$ is bijective.
\end{proposition}

\begin{proof}
Suppose~$f(1)=f'(1)$. Invariance under translation by~$g$ then gives~$f(g)=f'(g)$ for each~$g\in G$. Thus~$f=f'$, and the surjection~$\varepsilon$ is bijective. Conversely the kernel of a bijection is the invariant diagonal. For~$d>1$ and~$|X|>1$ the cardinality~$|Z|=|X|^d$ rules out bijectivity. This applies even to the trivial~$H$-action, which extends trivially to~$G$.
\end{proof}

For finite groups the trivial extension illustrates the distinction in Theorem~\ref{thm:coherent-image} directly. Its orbit maps are the constant functions. Evaluation on these functions gives the desired presentation, even when evaluation on all functions fails the kernel test.

\section{Extending an action on a fixed set}\label{sec:centralizer}

Coinduction allowed us to consider all the possible orbit maps of one point. For a normal subgroup we can reverse the roles of the point and the group element. Fix~$g\in G$ and ask which permutations of the entire set could represent~$g$. Any two answers differ by a permutation commuting with the given action. In this way the centralizer enters before we ask whether the permutations can be made to respect multiplication.

In this section and Sections~\ref{sec:normalizer}--\ref{sec:virtual}, $G$ is a profinite group and $N\trianglelefteq G$ is open.
The quotient $Q=G/N$ is finite. All actions on finite sets are assumed
continuous, and finite groups carry the discrete topology. The results
therefore include the case of finite $G$.

Fix a finite $N$-set $X$, with action
\[
  \rho:N\longrightarrow\Sym(X).
\]
An extension on the fixed set $X$ is a continuous homomorphism
$\alpha:G\to\Sym(X)$ whose restriction to $N$ is $\rho$. The set of
such homomorphisms is denoted $\operatorname{Ext}_G(\rho)$.
A permutation conjugating one extension into another has to preserve the prescribed~$N$-action. Its possible values therefore lie in
\[
  A_X=\Aut_N(X)=C_{\Sym(X)}(\rho(N)).
\]
Conjugation gives the action groupoid
\[
  \ExtAct_G(X)=\operatorname{Ext}_G(\rho)\mathbin{/\mkern-6mu/}A_X.
\]
This is equivalent to the groupoid of finite continuous~$G$-sets whose restriction is isomorphic to~$X$, with equivariant bijections as arrows. Indeed, transport the action along any such isomorphism. A second choice changes the transported action by precisely the conjugation just described.

\begin{remark}[Identifications and automorphisms]
If we retain an identification~$\theta:\Res_N^G Y\xrightarrow{\sim}X$ and require morphisms to respect it, each morphism becomes the identity permutation after transport to~$X$. The resulting groupoid is equivalent to the discrete set~$\operatorname{Ext}_G(\rho)$. In~$\ExtAct_G(X)$ we forget the identification. The automorphisms thus restored will enter the count of actions on the fixed set.
\end{remark}

\subsection{The transporter extension}

If~$s$ represents~$g$, conjugation by~$s$ on~$\rho(N)$ must agree with conjugation by~$g$ before applying~$\rho$. Collect all pairs that pass this test in
\[
 \widetilde E_X=
 \{(g,s)\in G\times\Sym(X):
   s\rho(n)s^{-1}=\rho(gng^{-1})\text{ for every }n\in N\},
\]
and let $I_X\subseteq G$ be its image under projection to $G$.
Thus $I_X$ is the stabilizer of the isomorphism class of the $N$-action
under conjugation by~$G$. For a fixed~$g\in I_X$ the solutions~$s$ differ by right multiplication by~$A_X$. On the other hand, once we choose~$s$ for~$g$, the permutation for~$gn$ has to be~$s\rho(n)$. We impose the latter requirement by passing to the quotient
\[
 \Delta_\rho(N)=\{(n,\rho(n)):n\in N\},
 \qquad E_X=\widetilde E_X/\Delta_\rho(N).
\]

\begin{theorem}[Transporter criterion]\label{rl:thm:transporter}
The group $I_X$ is an open subgroup containing $N$. The group $E_X$ is
finite, and there is a natural exact sequence
\begin{equation}\label{rl:eq:transporter-extension}
 1\longrightarrow A_X\longrightarrow E_X
   \xrightarrow{p} I_X/N\longrightarrow1,
 \qquad a\longmapsto[(1,a)].
\end{equation}
The action $\rho$ extends to $G$ if and only if $I_X=G$ and
\eqref{rl:eq:transporter-extension} splits. When $I_X=G$, there is a
natural bijection
\begin{equation}\label{rl:eq:split-bijection}
 \operatorname{Ext}_G(\rho)\xrightarrow{\sim}\Spl(p),
 \qquad
 \alpha\longmapsto\bigl(gN\longmapsto[(g,\alpha(g))]\bigr).
\end{equation}
It is equivariant for the conjugation action of $A_X$, and hence gives
an isomorphism of action groupoids
\[
 \ExtAct_G(X)\cong\Spl(p)\mathbin{/\mkern-6mu/}A_X.
\]
For a corresponding pair $(\alpha,\sigma)$, its automorphism group is
\[
 \Aut_G(X,\alpha)
 =\{a\in A_X:a\sigma(q)a^{-1}=\sigma(q)\text{ for all }q\in Q\}.
\]
\end{theorem}

\begin{proof}
If $(g,s),(h,t)\in\widetilde E_X$, then for every $n\in N$,
\[
 st\rho(n)(st)^{-1}
 =s\rho(hnh^{-1})s^{-1}
 =\rho(ghn(gh)^{-1}).
\]
The condition also holds for the identity and is preserved by inversion. Each defining equality is closed, so~$\widetilde E_X$ is a closed subgroup of~$G\times\Sym(X)$, hence profinite. Its projection~$I_X$ contains~$N$ and is therefore open. The graph~$\Delta_\rho(N)$ is closed, and the very condition defining a transporter gives
\[
 (g,s)(n,\rho(n))(g,s)^{-1}
 =(gng^{-1},\rho(gng^{-1})),
\]
proving normality.

The induced projection~$p:E_X\to I_X/N$ is surjective. In its kernel, a representative~$(n,s)$ satisfies~$\rho(n)^{-1}s\in A_X$ and
\[
 [(n,s)]=[(1,\rho(n)^{-1}s)].
\]
Only the identity of~$\Delta_\rho(N)$ has first coordinate~$1$. Thus every kernel element has exactly one such representative, proving exactness. The quotient and kernel in~\eqref{rl:eq:transporter-extension} are finite, so~$E_X$ is finite. Its Hausdorff quotient topology is discrete, as one can also see from the homeomorphism
\[
 N\times A_X\longrightarrow
 \widetilde E_X\cap(N\times\Sym(X)),
 \qquad(n,a)\longmapsto(n,\rho(n)a)
\]
over the open subgroup~$N$. The graph corresponds to~$N\times\{1\}$, an open set.

An extension~$\alpha$ provides a transporter~$(g,\alpha(g))$ for every~$g$, forcing~$I_X=G$. For~$n\in N$ we have
\[
 (gn,\alpha(gn))=(g,\alpha(g))(n,\rho(n)).
\]
Thus the class of~$(g,\alpha(g))$ depends only on~$gN$. Multiplication of pairs now gives the splitting in~\eqref{rl:eq:split-bijection}.

Conversely suppose~$I_X=G$ and choose a homomorphic section~$\sigma:Q\to E_X$. The essential feature of the quotient by the graph is that for each \emph{prescribed}~$g$ there is exactly one permutation~$s_g$ satisfying
\[
 [(g,s_g)]=\sigma(gN).
\]
Right multiplication by an element of~$\Delta_\rho(N)$ brings any representative to first coordinate~$g$, and only the identity preserves this coordinate. The product of the representatives for~$g$ and~$h$ represents~$\sigma(ghN)$ with first coordinate~$gh$. Uniqueness gives~$s_{gh}=s_gs_h$. For~$n\in N$ we must similarly have~$s_n=\rho(n)$ since~$[(n,s_n)]=1$. On an open coset~$gN$ the resulting homomorphism~$\alpha$ is given by~$gn\mapsto s_g\rho(n)$ and is continuous. This recovers the action and is inverse to the construction of the section.

Finally,
\[
 [(1,a)][(g,\alpha(g))][(1,a^{-1})]
 =[(g,a\alpha(g)a^{-1})],
\]
so the bijection intertwines conjugation by~$A_X$. This identifies the action groupoids and, by taking stabilizers, the automorphism groups.
\end{proof}

Even before choosing a splitting, the existence of individual transporters tells us which finite quotient of~$G$ to use.

\begin{lemma}[Finite quotient reduction]\label{rl:lem:finite-reduction}
If $I_X=G$, then $K_\rho=\ker(\rho)$ is open and normal in $G$.
Every extension of $\rho$ factors through the finite group $G/K_\rho$.
\end{lemma}
\begin{proof}
Continuity makes~$K_\rho$ open in~$N$, hence in~$G$. For each~$g\in G$ choose a transporter~$(g,s)$. If~$n\in K_\rho$, then~$\rho(gng^{-1})=s\rho(n)s^{-1}=1$. Thus the kernel is normal in~$G$. Every extension kills it since its values on~$N$ are prescribed.
\end{proof}

\subsection{The obstruction to multiplicativity}

Assume $I_X=G$ and write $A=A_X$. Choose a normalized set-theoretic
section $e:Q\to E_X$, with $e(1)=1$. Define
\[
 \theta_q(a)=e(q)ae(q)^{-1},
 \qquad c(q,r)=e(q)e(r)e(qr)^{-1}.
\]
Here~$c(q,r)$ measures the discrepancy between multiplying before and after taking representatives. The order of the factors matters, since the same discrepancy affects the conjugation maps~$\theta_q$.

\begin{proposition}[Explicit nonabelian factor system]\label{rl:prop:factor}
The functions $(\theta,c)$ satisfy
\begin{align}
 \theta_q\theta_r&=\Ad_{c(q,r)}\theta_{qr},\label{rl:eq:factor1}\\
 c(q,r)c(qr,s)&=\theta_q(c(r,s))c(q,rs),\label{rl:eq:factor2}
\end{align}
with $\theta_1=\id$ and $c(1,q)=c(q,1)=1$. Changing the section to
$e'(q)=b(q)e(q)$, where $b(1)=1$, changes these data to
\begin{align}
 \theta'_q&=\Ad_{b(q)}\theta_q,\label{rl:eq:gauge1}\\
 c'(q,r)&=b(q)\theta_q(b(r))c(q,r)b(qr)^{-1}.\label{rl:eq:gauge2}
\end{align}
An extension of $\rho$ exists if and only if there is a function
$b:Q\to A$, $b(1)=1$, for which the right side of
\eqref{rl:eq:gauge2} is $1$ for every $q,r$.
\end{proposition}
\begin{proof}
Conjugate by the two sides of~$e(q)e(r)=c(q,r)e(qr)$ to get~\eqref{rl:eq:factor1}. In the product~$e(q)e(r)e(s)$, multiplying the last two factors first puts~$c(r,s)$ to the right of~$e(q)$. Moving it to the left replaces it by~$\theta_q(c(r,s))$. Comparing the coefficients of~$e(qrs)$ gives~\eqref{rl:eq:factor2}. The same operation moves~$b(r)$ past~$e(q)$ in the product of two new representatives, giving~\eqref{rl:eq:gauge2}. Conjugation by the new representative gives~\eqref{rl:eq:gauge1}. Every normalized section is obtained this way and is multiplicative exactly when~$c'=1$. Apply Theorem~\ref{rl:thm:transporter}.
\end{proof}

When~$A_X$ is abelian, changing representatives still changes the discrepancy, but leaves the action on the coefficients fixed.

\begin{corollary}[Abelian centralizer]\label{rl:cor:abelian}
Suppose $I_X=G$ and $A_X$ is abelian. Conjugation in $E_X$ gives a well-defined
$Q$-module structure on $A_X$, and the factor system determines a
class
\[
 o_X=[c]\in H^2(Q,A_X).
\]
The action extends precisely when $o_X=0$. When extensions exist,
their isomorphism classes form a torsor under $H^1(Q,A_X)$. A chosen
extension identifies this torsor with $H^1(Q,A_X)$. The automorphism
group of every extension is $A_X^Q$.
\end{corollary}
\begin{proof}
Inner automorphisms of~$A_X$ are trivial. Thus~\eqref{rl:eq:factor1} makes~$\theta$ an action independent of the section. Now~\eqref{rl:eq:factor2} is the normalized~$2$-cocycle equation, and~\eqref{rl:eq:gauge2} allows exactly the changes by a coboundary. Hence the class vanishes precisely when the discrepancy can be removed.

Fix one splitting~$\sigma_0$. Every other section has a unique expression~$\sigma(q)=b(q)\sigma_0(q)$, and multiplicativity reduces to
\[
 b(qr)=b(q)\theta_q(b(r)).
\]
Conjugation by~$a\in A_X$ replaces~$b(q)$ by~$a b(q)\theta_q(a)^{-1}$. Taking orbits therefore identifies the classes with~$H^1(Q,A_X)$ relative to~$\sigma_0$, and taking stabilizers gives~$A_X^Q$ for every splitting.
\end{proof}

\begin{remark}
For nonabelian~$A_X$ even the conjugation maps change by inner automorphisms in~\eqref{rl:eq:gauge1}. After fixing a splitting the calculation with~$b$ still gives the pointed nonabelian set~$H^1(Q,A_X)$ for the induced action. Without a splitting one must use the factor equations themselves. These are the classical group extension calculations~\cite{Brown} for the transporter extension.
\end{remark}

\section{Orbit types and normalizer reduction}\label{sec:normalizer}

Suppose one copy of a transitive~$N$-set fails to extend. Several copies might extend, since an element of~$G$ can permute them. Repeating the preceding calculation would change the centralizer every time we changed the multiplicity. To keep one group fixed, we shall choose a stabilizer~$K$ and look at the points it fixes in every copy.

The group $G$ acts by conjugation on the set of $N$-conjugacy classes
of open subgroups of $N$. Since $N$ acts trivially on this set, the
action factors through $Q$. Such a class $[K]_N$ is the type of the
transitive finite $N$-set $N/K$.

The subgroup~$K$ and its conjugacy class~$[K]_N$ need not have the same stabilizer under conjugation. To distinguish them, for an open~$K\leq N$ put
\begin{equation}\label{rl:eq:normalizer-data}
 D=N_G(K),\quad I=I_K=ND,\quad Q_K=I/N,\quad
 E=D/K,\quad W=(D\cap N)/K.
\end{equation}
The groups~$E,W,Q_K$ are finite since~$K$ is open in~$G$. The map~$dK\mapsto dN$ gives the exact sequence
\begin{equation}\label{rl:eq:normalizer-extension}
 1\longrightarrow W\longrightarrow E\xrightarrow{\pi}Q_K
 \longrightarrow1.
\end{equation}
Let $\Omega_K$ be the $G$-orbit of $[K]_N$, and choose one representative
$K_t\le N$ for each $t\in\Omega_K$. For $m\in\Nn$ define
\[
 X_{K,m}=\coprod_{t\in\Omega_K}(N/K_t)^{\amalg m}.
\]
Its isomorphism class is independent of the choices.

\begin{lemma}[Inertia and the normalizer extension]\label{rl:lem:normalizer}
The stabilizer of $[K]_N$ in $G$ is $I=N N_G(K)$. The transporter
extension of the transitive $N$-set $N/K$, with ambient group $I$, is
canonically isomorphic to~\eqref{rl:eq:normalizer-extension}. Under this
isomorphism $aK\in W$ acts on $N/K$ by
\[
 nK\longmapsto na^{-1}K.
\]
\end{lemma}
\begin{proof}
Fixing~$[K]_N$ means that~$gKg^{-1}=nKn^{-1}$ for some~$n\in N$, or equivalently~$n^{-1}g\in N_G(K)$. This identifies the inertia group~$I$.

The normalizer has the advantage that it supplies a distinguished transporter fixing the coset~$K$. For~$h\in N_G(K)$ take
\[
 \tau_h(nK)=hnh^{-1}K.
\]
These permutations give a homomorphism~$h\mapsto[(h,\tau_h)]$ from~$N_G(K)$ to~$E_{N/K}$. To see that it is onto, write~$s(K)=uK$ for an arbitrary transporter pair~$(g,s)$. The transporter condition determines every other value by the formula
\[
 s(nK)=gng^{-1}uK.
\]
It also gives equality of stabilizers~$gKg^{-1}=uKu^{-1}$. Thus~$h=u^{-1}g$ normalizes~$K$ and~$(g,s)=(u,\rho(u))(h,\tau_h)$. Passing to the quotient removes the first factor.

A trivial class requires~$h\in N$ and~$\tau_h=\rho(h)$. Evaluation at~$K$ gives~$hK=K$. Conversely for~$h\in K$ the right multiplication by~$h^{-1}$ in~$\tau_h$ has no effect on cosets, so the kernel is exactly~$K$. For any~$h\in N_N(K)$ the representative with first coordinate~$1$ is~$(1,\rho(h)^{-1}\tau_h)$, acting by~$nK\mapsto nh^{-1}K$. This also verifies the convention on the kernel of the extension.
\end{proof}

In a copy of~$N/K$, the points fixed by~$K$ are exactly the cosets of~$K$ in~$N_N(K)$. Thus each copy contributes one regular~$W$-orbit. The advantage of using all these points is that we need never single out a base point in any copy.

\begin{theorem}[The category of a single orbit type]
\label{rl:thm:normalizer-category}
Let $\mathcal C_K(I)$ be the full subcategory of finite continuous
$I$-sets whose $N$-orbits all have type $N/K$. Let $\mathcal F_W(E)$
be the full subcategory of finite $E$-sets on which $W$ acts freely.
Taking $K$-fixed points gives an equivalence of categories
\[
 \mathcal C_K(I)\xrightarrow{\sim}\mathcal F_W(E),
 \qquad X\longmapsto X^K.
\]
An inverse sends an $E$-set $Y$, inflated to $D=N_G(K)$, to
$I\times_DY$. Under this equivalence the $N$-orbits of $X$
correspond to the $W$-orbits of $X^K$.
\end{theorem}
\begin{proof}
For~$x\in X^K$ the subgroup~$N_x$ contains~$K$ and is conjugate to it in~$N$. Equality of their finite indices forces~$N_x=K$. Hence~$D$ preserves~$X^K$, acts through~$E$, and the subgroup~$W$ acts freely. Each~$N$-orbit meets~$X^K$, and any element of~$N$ relating two points in this intersection normalizes their common stabilizer~$K$. The intersection is therefore one~$W$-orbit.

To recover~$X$, translate the fixed points by~$I$. With the convention~$[id,y]=[i,dy]$ for~$i\in I$ and~$d\in D$, the map
\[
 I\times_DX^K\longrightarrow X,\qquad[i,x]\longmapsto ix
\]
is surjective by the orbit description. If~$ix=jy$ for~$x,y\in X^K$, then~$j^{-1}i$ conjugates~$N_x=K$ to~$N_y=K$ and so belongs to~$D$. This is exactly the identification in the induced set.

Conversely inflate~$Y$ to~$D$ and induce to~$I$. The result is finite and continuous since~$D$ is open of finite index and point stabilizers are conjugate to open stabilizers in~$D$. As~$I=ND$, restriction identifies~$I\times_DY$ with~$N\times_{D\cap N}Y$. The stabilizer in~$D\cap N$ of each~$y$ is~$K$ by freeness over~$W$, so all~$N$-orbits have the prescribed type.

The inclusion~$y\mapsto[1,y]$ identifies~$Y$ with~$(I\times_DY)^K$. Indeed if~$[i,y]$ is fixed, each~$i^{-1}ki$ for~$k\in K$ belongs to~$D\cap N$ and fixes~$y$. Hence~$i^{-1}Ki\subseteq K$, again an equality by finite index. Thus~$i\in D$ and~$[i,y]=[1,iy]$. Both identifications commute with arbitrary equivariant maps, proving the categorical equivalence.
\end{proof}

\begin{remark}
The preceding equivalence concerns full categories of finite actions.
These categories need not be pretoposes. If $W\ne1$, the category
$\mathcal F_W(E)$ has no terminal object. The regular $E$-set belongs
to it, and $\Hom_E(E,T)\cong T$ forces any terminal object $T$ to have
one element, on which $W$ cannot act freely. The equivalence will be
used to classify objects and equivariant bijections.
\end{remark}

To pass from~$I$ to~$G$, we must restore the other types in~$\Omega_K$. The action prescribes exactly how many copies of each to restore.

\begin{proposition}[Reduction to an inertia group]\label{rl:prop:inertia}
Induction and extraction of the $[K]_N$-isotypic part give mutually
inverse equivalences of groupoids
\[
 \ExtAct_I((N/K)^{\amalg m})\simeq\ExtAct_G(X_{K,m}).
\]
More generally, a finite $N$-set $X$ can extend to $G$ only if its
orbit multiplicities are constant on every $G$-orbit of $N$-orbit
types. If this condition holds and $m_\Omega$ denotes the common
multiplicity, its extension groupoid is the product of the extension
groupoids of the blocks $X_{K,m_\Omega}$.
\end{proposition}
\begin{proof}
In any extension,~$N_{gx}=gN_xg^{-1}$. Consequently translation by~$g$ gives a bijection between the orbits of each type and the orbits of the conjugate type. Their multiplicities agree. The union corresponding to each~$G$-orbit of types is~$G$-stable and is preserved by every equivariant bijection. Since actions on the distinct unions combine by disjoint sum, the groupoid is the indicated product.

It remains to describe one factor. For~$m=0$ both groupoids are terminal. Otherwise, in a lift~$Y$ of~$X_{K,m}$ let~$Y_0$ be the union of all~$N$-orbits of type~$[K]_N$. Its setwise stabilizer is~$I$ and it restricts to~$(N/K)^{\amalg m}$. The map
\[
 G\times_IY_0\longrightarrow Y,\qquad[g,y]\longmapsto gy,
\]
is bijective because the translates of~$Y_0$ are the distinct isotypic parts indexed by~$G/I$. Conversely, in an induced action the part of type~$[K]_N$ recovers the original~$I$-set. These identifications are natural for equivariant bijections.
\end{proof}

One can see explicitly how the fixed-set obstruction changes with~$m$. The freedom to permute the copies contributes a symmetric group, but the transporters on the copies must all represent the same coset.

\begin{proposition}[The extension for repeated orbits]\label{rl:prop:wreath}
For $m\ge1$, the transporter extension for $(N/K)^{\amalg m}$ over
$I/N=Q_K$ is isomorphic to
\begin{equation}\label{rl:eq:wreath-extension}
 1\longrightarrow W\wr S_m\longrightarrow
 \bigl(E\times_{Q_K}\cdots\times_{Q_K} E\bigr)\rtimes S_m
 \longrightarrow Q_K\longrightarrow1.
\end{equation}
Here the fibre product has $m$ factors, $S_m$ permutes them,
and the projection records their common image in $Q_K$.
\end{proposition}
\begin{proof}
Label the copies. A transporter with first coordinate~$g\in I$ permutes the copies and gives on each a transporter for~$N/K$. Passing to the quotient gives~$m$ elements of~$E$ over~$gN$. Conversely each of these elements has a unique representative with first coordinate~$g$. Together with the permutation they assemble to a transporter of the union. Replacing~$g$ by~$gn$ multiplies all representatives on the right by~$(n,\rho(n))$, precisely the diagonal identification.

Index the coordinates by the target copies. In the composite of~$((e_i),\sigma)$ with~$((f_i),\tau)$, the coordinate ending at~$i$ passed through~$\sigma^{-1}(i)$. The product is therefore~$((e_i f_{\sigma^{-1}(i)}),\sigma\tau)$, with the common image in~$Q_K$ as projection and kernel~$W^m\rtimes S_m$.
\end{proof}

\section{The lifting monoid and the enumeration of lifts}\label{sec:multiplicity}

The group in~\eqref{rl:eq:wreath-extension} depends on~$m$, but the transitive summands available for a lift do not. We can therefore let the multiplicity vary and determine all possible values at once. Each transitive summand will contribute a fixed number of copies of every type in~$\Omega_K$.

Let~$\mathcal L_K$ be a set of representatives for the
$N_G(K)$-conjugacy classes of subgroups
\[
 K\le L\le N_G(K),\qquad L\cap N=K.
\]
It is finite, because all such subgroups contain $K$ and hence
correspond to subgroups of the finite group $E$. Define
\[
 w_L=[I:NL],\qquad a_L=|N_G(L)/L|,
\]
and let $\mathcal P_K$ be the set of subgroups $P\le Q_K$ for which
the restriction of~\eqref{rl:eq:normalizer-extension} to $P$ splits.
The first integer~$w_L$ records this contribution for~$G/L$. The second,~$a_L$, is the order of~$\Aut_G(G/L)$. It will matter when we distinguish an action on a given set from its isomorphism class. We use formal power series throughout.

\begin{theorem}[Multiplicity, classification, and enumeration]
\label{rl:thm:multiplicity}
Fix an open subgroup~$K\leq N$ and a multiplicity~$m\in\Nn$.
\begin{enumerate}
\item The finite $N$-set $X_{K,m}$ extends to $G$ if and only if
\begin{equation}\label{rl:eq:multiplicity-monoid}
 m\in S_K:=\Bigl\langle[Q_K:P]:P\in\mathcal P_K\Bigr\rangle
       =\langle w_L:L\in\mathcal L_K\rangle\subseteq\Nn.
\end{equation}
In particular, $|Q_K|\Nn\subseteq S_K$.
\item Every extension, up to $G$-equivariant isomorphism, is uniquely
of the form
\begin{equation}\label{rl:eq:lift-decomposition}
 Y\cong\coprod_{L\in\mathcal L_K}(G/L)^{\amalg b_L},
 \qquad b_L\in\Nn,\qquad\sum_L w_L b_L=m.
\end{equation}
Its automorphism group is
\begin{equation}\label{rl:eq:lift-aut}
 \Aut_G(Y)\cong
 \prod_{L\in\mathcal L_K}\bigl((N_G(L)/L)\wr S_{b_L}\bigr).
\end{equation}
\item If $c_m$ is the number of isomorphism classes of extensions,
then
\begin{equation}\label{rl:eq:iso-generating}
 \sum_{m\ge0}c_mz^m
   =\prod_{L\in\mathcal L_K}(1-z^{w_L})^{-1}.
\end{equation}
The groupoid cardinalities satisfy
\begin{equation}\label{rl:eq:mass-generating}
 \sum_{m\ge0}\left(\sum_{[Y]\in\pi_0\ExtAct_G(X_{K,m})}
                  \frac1{|\Aut_G(Y)|}\right)z^m
   =\exp\left(\sum_{L\in\mathcal L_K}\frac{z^{w_L}}{a_L}\right).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Choose a point in a transitive summand~$Y$ of a lift. By translating it, we may arrange that its stabilizer in~$N$ is exactly~$K$. Its stabilizer~$L$ in~$G$ then satisfies~$L\cap N=K$. Normality of~$N$ implies~$K\trianglelefteq L$, so~$L\leq N_G(K)$. Conversely every subgroup in the definition of~$\mathcal L_K$ is open, since it contains~$K$, and gives a transitive finite continuous action~$G/L$. Two such subgroups are conjugate in~$G$ only by an element normalizing their common intersection~$K$ with~$N$. This explains the conjugacy convention in~$\mathcal L_K$.

To count the copies, index the~$N$-orbits in~$G/L$ by~$N\backslash G/L=G/NL$. At~$gL$ the stabilizer in~$N$ is~$gKg^{-1}$. Its type is~$[K]_N$ precisely when~$g\in I$. Thus the cosets in~$I/NL$ count exactly the orbits of this type. Translation gives the same count for every other type in~$\Omega_K$, so
\begin{equation}\label{rl:eq:restriction-transitive}
 \Res_N^G(G/L)\cong X_{K,w_L}.
\end{equation}
Applying~\eqref{rl:eq:restriction-transitive} to the unique decomposition of a finite action into transitive orbits yields~\eqref{rl:eq:lift-decomposition}. In particular the weights~$w_L$ generate~$S_K$ additively.

To express the weights as splitting indices, put~$P=NL/N$. The subgroup~$L/K$ of~$E$ meets~$W$ trivially and projects isomorphically onto~$P$. Inverting this projection gives a splitting of~$\pi^{-1}(P)\to P$. Conversely take the inverse image in~$N_G(K)$ of the image of a splitting. The resulting subgroup~$L$ meets~$N$ in~$K$. Both descriptions give~$w_L=[Q_K:P]$, proving~\eqref{rl:eq:multiplicity-monoid}. The trivial subgroup always admits a splitting, so~$|Q_K|\in S_K$.

An automorphism of~$G/L$ is determined by the image of~$L$, which must have stabilizer~$L$. The convention~$aL:gL\mapsto ga^{-1}L$ therefore identifies the automorphism group with~$N_G(L)/L$. On~$b_L$ copies one may also permute the copies, independently for distinct transitive types. This gives~\eqref{rl:eq:lift-aut}.

For isomorphism classes each choice of~$b_L$ contributes once, giving a geometric series for each~$L$ and hence~\eqref{rl:eq:iso-generating}. For groupoid cardinality the same choice has weight inverse to the automorphism order. Since~$(N_G(L)/L)\wr S_a$ has order~$a_L^a a!$, the geometric series are replaced by exponential series,
\[
 \prod_L\sum_{a\ge0}\frac{z^{aw_L}}{a_L^a a!}
 =\exp\left(\sum_L\frac{z^{w_L}}{a_L}\right),
\]
which is~\eqref{rl:eq:mass-generating}.
\end{proof}

\begin{remark}[Automorphisms in the finite normalizer quotient]
For every $L\in\mathcal L_K$, a normalizer of $L$ in $G$ also
normalizes $L\cap N=K$. Hence $N_G(L)\le D=N_G(K)$, and quotienting
by $K$ gives
\[
 N_G(L)/L\cong N_E(L/K)/(L/K).
\]
Thus all the stabilizer weights and automorphism groups in
Theorem~\ref{rl:thm:multiplicity} are computed inside the single
finite extension $1\to W\to E\to Q_K\to1$.
\end{remark}

To count extensions on a fixed set, one restores the identification with the original~$N$-set. The mass series has already divided out exactly the changes of identification that leave a given extension unchanged.

\begin{corollary}[Number of actions on a fixed set]\label{rl:cor:labeled}
Write $a=|W|$ and $t=|\Omega_K|=[G:I]$. The number of extensions
on a fixed $N$-set $X_{K,m}$ is
\[
 (a^m m!)^t
 \sum_{\substack{(b_L)\in\Nn^{\mathcal L_K}\\\sum_Lw_L b_L=m}}
 \prod_{L\in\mathcal L_K}\frac{1}{a_L^{b_L}b_L!}.
\]
\end{corollary}
\begin{proof}
For each of the~$t$ types the~$m$ copies can be permuted, and each copy has~$a$ automorphisms. Thus~$|\Aut_N(X_{K,m})|=(a^m m!)^t$. The stabilizer of an extension~$Y$ under conjugation is~$\Aut_G(Y)$. Its orbit therefore contributes~$(a^m m!)^t/|\Aut_G(Y)|$ actions. Summing over~\eqref{rl:eq:lift-decomposition} gives the formula.
\end{proof}

\begin{remark}[Uniform finite quotient]
For~$m\geq1$, even if we keep every individual action, one finite quotient of~$G$ suffices for all~$X_{K,m}$. In fact~$\core_G(K)=\bigcap_{g\in G}gKg^{-1}$ is open since~$K$ has finitely many conjugates. Each~$L\in\mathcal L_K$ contains this normal subgroup, so it acts trivially on every~$G/L$. All the lifts therefore factor through~$G/\core_G(K)$. Section~\ref{rex:sec-profinite} examines what remains of this assertion for closed~$N$.
\end{remark}

\section{Actual and virtual extension}\label{sec:virtual}

In~\eqref{rl:eq:lift-decomposition} one could solve the equation for~$m$ much more easily if the~$b_L$ were allowed to be negative. The resulting divisibility test has an exact interpretation in the Burnside ring. How much does it lose for actual actions?

\subsection{The conductor of the lifting monoid}

Every liftable multiplicity is divisible by
\[
 \delta_K=\gcd\{w_L:L\in\mathcal L_K\}.
\]
Divide out this common factor. Put~$S'_K=\delta_K^{-1}S_K\subseteq\Nn$ and let its least positive generator be
\[
 h_K=\min\{w_L/\delta_K:L\in\mathcal L_K\}.
\]
Once a number occurs, adding~$h_K$ gives another. The missing information is therefore the first occurrence of each residue.

\begin{proposition}[Conductor formula]\label{rl:prop:conductor}
The monoid $S'_K$ is a numerical semigroup. For each
$r\in\{0,\ldots,h_K-1\}$ let
\[
 u_r=\min\{u\in S'_K:u\equiv r\pmod{h_K}\}.
\]
These minima exist, and its conductor is
\[
 c_K=\max_r u_r-h_K+1.
\]
Consequently, for every sufficiently large $m$, the set $X_{K,m}$
extends precisely when $\delta_K\mid m$. Every multiple of $\delta_K$
at least $\delta_Kc_K$ is a liftable multiplicity.
The values $u_r$ are shortest-path distances from $0$ in the directed
graph on $\Z/h_K\Z$ with an edge of weight $w_L/\delta_K$ from $r$ to
$r+w_L/\delta_K$ for every $L$.
\end{proposition}
\begin{proof}
Modulo~$h_K$ we can subtract a generator by adding it sufficiently many times, since each residue has finite order. The generated submonoid of~$\Z/h_K\Z$ is therefore a subgroup. The normalized generators have gcd~$1$, so every residue occurs.

In residue~$r$ the progression~$u_r+h_K\Nn$ is contained in~$S'_K$ and accounts for all its elements in that residue by minimality of~$u_r$. Thus the last gap is~$\max_r(u_r-h_K)$, with value~$-1$ if there are no gaps. Adding one gives the conductor, and restoring the factor~$\delta_K$ gives the assertion about~$m$.

Each path from zero records a sum of normalized generators. Its weight is the sum itself and its endpoint is the residue of that sum. Conversely every such sum defines a path by adjoining its terms successively. Minimizing the weight gives~$u_r$.
\end{proof}

\subsection{The image of Burnside restriction}

In a virtual action we can subtract entire transitive summands. A priori one might try to use cancellation between different orbits of types. The form of restriction computed above prevents this.

\begin{proposition}[Actual and virtual extension]\label{rl:prop:virtual}
Let $B(G)$ and $B(N)$ be the Burnside rings of finite continuous
sets with action, and put $u_K=[X_{K,1}]\in B(N)$. For an integer
$m$, there is a virtual $G$-set $v\in B(G)$ with
\[
 \Res_N^G(v)=m u_K
\]
if and only if $\delta_K\mid m$. For $m\ge0$, an actual finite
$G$-set with this restriction exists if and only if $m\in S_K$.
More generally, choose one $K_\Omega$ for every $G$-orbit $\Omega$
of $N$-orbit types. As additive subgroups of $B(N)^Q$,
\begin{equation}\label{rl:eq:virtual-image}
 \operatorname{im}(\Res_N^G:B(G)\to B(N))
 =\bigoplus_\Omega \delta_{K_\Omega}\Z\,u_{K_\Omega}.
\end{equation}
The image of the additive monoid of actual finite $G$-sets is
$\bigoplus_\Omega S_{K_\Omega}u_{K_\Omega}$.
\end{proposition}
\begin{proof}
The transitive finite~$N$-sets form an additive basis of~$B(N)$. Conjugation permutes the basis through the finite group~$Q$, so an invariant element has constant coefficients on its orbits. The orbit sums~$u_{K_\Omega}$ therefore form a basis of~$B(N)^Q$.

By Theorem~\ref{rl:thm:multiplicity}, each transitive~$G$-set contributes to just one basis vector in this description. For the orbit of~$K$ the possible coefficients are exactly the~$w_L$. Their integer span is~$\delta_K\Z$, and their nonnegative integer span is~$S_K$. No contribution in another orbit can affect this coefficient, even after subtraction. Taking the direct sum gives~\eqref{rl:eq:virtual-image} and its monoid counterpart, including the assertions for~$m u_K$.
\end{proof}

\begin{corollary}
The additive cokernel of Burnside restriction inside the invariant
subgroup is
\[
 B(N)^Q/\operatorname{im}(\Res_N^G)
 \cong\bigoplus_\Omega\Z/\delta_{K_\Omega}\Z.
\]
\end{corollary}

\begin{remark}
The cokernel detects the divisibility obstruction at every multiplicity. Among the nonnegative multiples of~$\delta_K$, it cannot distinguish a gap from an actual lift. The conductor locates the range in which this additional obstruction can occur.
\end{remark}

\section{Finite quotients and the detection of lifts}\label{rex:sec-profinite}

For an open normal subgroup~$N$ of a profinite group, the core of~$K$ gave a finite quotient carrying all lifts of a fixed orbit type. If~$N$ is merely closed, even~$K$ need not be open in~$G$. The kernel of the normalizer extension is still finite, which suggests asking first how much one can recover from this fact alone.

Let~$1\to W\to E\to Q\to1$ be a profinite extension with finite kernel.
For~$m\geq0$, write $mW$ for the disjoint union of $m$ regular $W$-orbits, and put
\[
 \Sigma(E,W)=\{m\in\Nn:mW\cong\Res_W^E Y
                  \text{ for a finite continuous }E\text{-set }Y\}.
\]
Write $\mathcal E_m(E,W)$ for the groupoid of these $E$-sets and equivariant bijections, without a fixed identification of the restriction with $mW$.
For finite $E$ these are the monoid and groupoid of Theorem~\ref{rl:thm:multiplicity}, with $G=E$, $N=W$, and $K=1$.

\subsection{One lift at each possible multiplicity}

\begin{proposition}\label{rex:prop-profinite-spectrum}
Let $1\to W\to E\xrightarrow{\pi}Q\to1$ be an extension of
profinite groups with $W$ finite.  Define $\Sigma(E,W)$ using
finite continuous $E$-sets.  Then
\[
 \Sigma(E,W)=
 \Big\langle[Q:S]:S\leq Q\text{ open},\
       \pi^{-1}(S)\to S\text{ splits continuously}
                  \Big\rangle_{\Nn}.
\]
There is an open normal subgroup $J\trianglelefteq E$ with
$J\cap W=1$ such that
\[
       \Sigma(E,W)=\Sigma(E/J,WJ/J).
\]
Here a splitting is a continuous group homomorphism right inverse to the indicated projection.
\end{proposition}

\begin{proof}
Consider a transitive summand~$E/L$, where~$L$ is open. Since~$W$ is normal, freeness over~$W$ is equivalent to~$L\cap W=1$. In this case~$\pi|_L$ is a continuous bijection from a compact group onto the open subgroup~$S=\pi(L)$ of~$Q$, hence a topological isomorphism. Its inverse is a splitting. The number of regular~$W$-orbits is~$[E:WL]=[Q:S]$.

Conversely a continuous homomorphic section over an open~$S$ has compact image~$L$ meeting~$W$ trivially. Since~$\pi^{-1}(S)=WL$, the index of~$L$ in~$E$ is~$|W|[Q:S]$. A closed subgroup of finite index is open, since its complement is a finite union of closed cosets. Thus each indicated index occurs. Taking disjoint sums gives the first assertion.

The list of splitting subgroups may be infinite. The monoid of indices it generates is nevertheless finitely generated. Indeed some open normal subgroup of~$E$ avoids every nonidentity element of the finite group~$W$. Its coset action gives a positive multiplicity. For any additive submonoid~$M\subseteq\Nn$ with least positive element~$d$, choose the least element~$m_a$ in each residue class~$a\bmod d$ that occurs. Every element of that class is~$m_a+td$ with~$t\geq0$. Hence~$d$ and the nonzero~$m_a$ suffice.

For each positive generator of~$\Sigma(E,W)$ in this finite list choose just one action realizing it. Its kernel is open and normal and meets~$W$ trivially by freeness and nonemptiness. Their intersection~$J$ has the same properties. The chosen actions and all their finite disjoint sums factor through~$E/J$, giving every multiplicity in~$\Sigma(E,W)$. Inflation gives the reverse inclusion.
\end{proof}

The restriction to one choice per generator is substantial, even for a split extension.

\begin{example}\label{ex:profinite-infinite-lifts}
Let $E=C_2\times\prod_{n\geq1}C_2$ and let $W=C_2$ be the first factor.
Every continuous character $\chi:\prod_{n\geq1}C_2\to C_2$ gives an extension
of the regular $W$-action on two points by $(w,q)\cdot x=w+\chi(q)+x$.
Projection onto the first factor already realizes every multiplicity by inflation, so~$\Sigma(E,W)=\Nn$. On the other hand the coordinate projections of the remaining factors give infinitely many distinct characters. The centralizer of the regular~$C_2$-action is~$C_2$ itself, and conjugation by it fixes every one of these actions. Thus~$\mathcal E_1(E,W)$ alone has infinitely many isomorphism classes.
\end{example}

\subsection{All lifts up to a given multiplicity}

To retain all actions up to a given size it is natural to count their possible stabilizers. Recall that a profinite group is \emph{small} if it has only finitely many open subgroups of each finite index.

\begin{proposition}[Finite quotients for all lifts]\label{prop:bounded-lifts}
For a profinite extension~$1\to W\to E\xrightarrow{\pi}Q\to1$ with~$W$ finite, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each~$M\geq1$ there is an open normal subgroup~$J_M$ of~$E$ with~$J_M\cap W=1$ such that every action in~$\mathcal E_m(E,W)$ for~$0\leq m\leq M$ factors through~$E/J_M$.
\item Each~$\mathcal E_m(E,W)$ has finitely many isomorphism classes.
\item The group~$E$ is small.
\item The group~$Q$ is small.
\end{enumerate}
One finite quotient carries all these actions simultaneously for every~$m$ if and only if~$E$ is finite.
\end{proposition}

\begin{proof}
Fix an open normal subgroup~$J_0$ of~$E$ with~$J_0\cap W=1$, using finiteness of~$W$ and separation of points by open normal subgroups.

If~$E$ is small, every point stabilizer occurring for~$m\leq M$ belongs to the finite collection of open subgroups of index at most~$|W|M$. Intersect all members of this collection with~$J_0$. The intersection is open and normal, since conjugation permutes the collection, and it acts trivially on every action in the prescribed range. This proves~\textup{(i)}.

To recover smallness from~\textup{(i)}, take any open~$L\leq E$ with~$[E:L]\leq d$. Its coset action need not be free over~$W$. Replacing~$L$ by~$L\cap J_0$ makes it free and increases the number of points by a factor of at most~$[E:J_0]$. Consequently the single bound~$M=d[E:J_0]$ suffices for all such~$L$. Looking at the stabilizer of the identity coset gives~$J_M\leq L\cap J_0$. Each~$L$ is now the inverse image of a subgroup of the same finite quotient~$E/J_M$, proving~\textup{(iii)}.

Condition~\textup{(i)} implies~\textup{(ii)} because a finite group has only finitely many actions on a fixed finite set. Conversely, under~\textup{(ii)} take one representative of each isomorphism class for~$m\leq M$. Intersect the kernels of these finitely many actions with~$J_0$. Isomorphic actions have identical kernels, so the resulting quotient works for all the actions, as in~\textup{(i)}.

Smallness descends to~$Q$ by inverse image. Conversely~$J_0$ maps isomorphically onto~$\pi(J_0)$, an open subgroup of~$Q$. An open subgroup of index~$d$ there has index~$d[Q:\pi(J_0)]$ in~$Q$. Thus~\textup{(iv)} makes~$J_0$ small. For~$[E:L]\leq d$ with~$L$ open,~$L\cap J_0$ has index at most~$d$ in~$J_0$, leaving finitely many possible intersections. Each has only finitely many overgroups, all unions of its finitely many cosets in~$E$. This gives~\textup{(iii)}.

Finally suppose a single open normal subgroup kills the actions for every~$m$. Applying this to~$E/(L\cap J_0)$ for every open normal~$L$ puts that subgroup in the intersection of all such~$L$, which is trivial. A profinite group with open identity is finite. Conversely for a finite group the identity quotient works.
\end{proof}

\begin{remark}[Application to a profinite orbit type]
If $N\trianglelefteq G$ is closed in a profinite group and
$K\leq N$ is open, choose $U\trianglelefteq G$ open with
$U\cap N\subseteq K$.  For $u\in U$ and $k\in K$,
the commutator $uku^{-1}k^{-1}$ lies in $U\cap N\subseteq K$.
Hence $U$ normalizes $K$, and $N_G(K)$ is open in $G$.
The normalizer extension
\[
 1\to N_N(K)/K\to N_G(K)/K\to NN_G(K)/N\to1
\]
has finite kernel. In particular the two inductions in Theorem~\ref{rl:thm:normalizer-category} and Proposition~\ref{rl:prop:inertia} are still from open subgroups. The argument identifying~$N_x$ with~$K$ for~$x\in X^K$ only compares finite indices in~$N$. Thus the lift groupoid for~$X_{K,m}$ is equivalent to~$\mathcal E_m(N_G(K)/K,N_N(K)/K)$.

For existence, Proposition~\ref{rex:prop-profinite-spectrum} gives one finite quotient for all multiplicities. For enumeration, if~$NN_G(K)/N$ is small, choose the quotient of Proposition~\ref{prop:bounded-lifts} for the desired degree~$M$. Inflation is fully faithful and every action in degrees at most~$M$ factors through that quotient. The formulas of Theorem~\ref{rl:thm:multiplicity} therefore give all coefficients through degree~$M$.
\end{remark}

\section{Divisibility, gaps and least multiplicities}\label{sec:examples}

How closely does the least positive multiplicity follow the divisibility test? For a cyclic group it is precisely the divisor in that test. Already for a central subgroup of order two the least multiplicity can be larger. A further question concerns the order of the central extension class, which tests the obstruction for one copy.

The notation $\Sigma(E,W)$ and $\mathcal E_m(E,W)$ is as in Section~\ref{rex:sec-profinite}.
All groups in this section are finite. For a group $A$, $\BG A$ denotes the groupoid
with one object and automorphism group $A$.

\subsection{Cyclic groups and roots of permutations}
\label{rex:sec-cyclic}

Let $G=C_n=\langle g\rangle$, let
$H=\langle g^q\rangle\cong C_d$, where $n=qd$, and let
$a_t$ be the multiplicity of the $H$-orbit of size $t$,
for~$t\mid d$. If~$\tau$ represents~$g^q$, we need a permutation~$\sigma$ with~$\sigma^q=\tau$. This suffices since~$\sigma^n=\tau^d=1$. For the existence and counting of such roots see~\cite{Pouyanne} and~\cite[Theorems 1--3]{LeanosMorenoRivera}.

The $q$th power of a $u$-cycle consists of $\gcd(u,q)$ cycles, each of length $u/\gcd(u,q)$. To obtain $c$ orbits of length $t$, we must have $u=tc$ and
\[
       \gcd(tc,q)=c,
\]
or equivalently~$c\mid q$ and~$\gcd(t,q/c)=1$. Thus every prime dividing~$t$ must contribute its full power in~$q$ to~$c$. Put
\[
 q_t=\prod_{\substack{\ell\mid t\\\ell\ {\rm prime}}}
                 \ell^{v_\ell(q)},\qquad R_t=q/q_t.
\]
The solutions are exactly~$c=q_ts$ with~$s\mid R_t$. Each~$u=tc$ divides~$n=qd$ since~$t\mid d$ and~$c\mid q$. The smallest contribution, obtained for~$s=1$, divides every other one. Hence the action extends precisely when~$q_t\mid a_t$ for all~$t\mid d$.

For the classification, write~$b_{t,s}$ for the number of~$G$-orbits of size~$tq_ts$. From the size~$u$ we recover~$c=\gcd(u,q)$ and~$t=u/c$, so distinct pairs give distinct types. The isomorphism classes are therefore indexed by nonnegative integers~$b_{t,s}$ satisfying
\[
       \sum_{s\mid R_t}s\,b_{t,s}=a_t/q_t.
\]
The group of automorphisms of the corresponding action is
\[
       \prod_{t\mid d}\prod_{s\mid R_t}
                         C_{tq_ts}\wr S_{b_{t,s}}.
\]

In particular, for $C_{p^2}\supset C_p$, $m$ free $C_p$-orbits
extend exactly when $m=ps$.  At that multiplicity there is one
isomorphism class, consisting of~$s$ regular~$C_{p^2}$-orbits. Its automorphism group is $C_{p^2}\wr S_s$.  On one fixed
$C_p$-set the number of extensions is
\[
       \frac{p^m m!}{p^{2s}s!}.
\]
For $C_4\supset C_2$ this becomes $(2s)!/s!$.

\subsection{Gaps for the center of \texorpdfstring{$\SL_2(\mathbb F_5)$}{SL2(F5)}}
\label{rex:sec-sl2}

Keep a central subgroup of order two, as in the last example, but take~$G=\SL_2(\mathbb F_5)$ and~$N=\{I,-I\}\cong C_2$. There will be two incomparable small weights. A third weight is redundant for deciding existence and indispensable for counting lifts.

\begin{theorem}\label{rex:thm-sl2}
The lifting spectrum of the free $N$-sets is
\begin{equation}\label{rex:sl2-spectrum}
 \Sigma(G,N)=\langle12,20\rangle_{\Nn}
       =\{0,12,20,24\}\ \cup\ \{4s:s\geq8\}.
\end{equation}
There is an equivalence
\begin{equation}\label{rex:sl2-groupoid}
 \mathcal E_m(G,N)\simeq
 \coprod_{\substack{a,b,c\geq0\\12a+20b+60c=m}}
 \BG\left[
  (C_4\wr S_a)\times(C_4\wr S_b)\times(G\wr S_c)
      \right].
\end{equation}
In particular its isomorphism-class and groupoid-cardinality series
are, respectively,
\begin{equation}\label{rex:sl2-gfs}
 \frac{1}{(1-z^{12})(1-z^{20})(1-z^{60})},
 \qquad
 \exp\left(\frac{z^{12}}4+\frac{z^{20}}4+\frac{z^{60}}{120}\right).
\end{equation}
For one fixed action of $N$ on $mN$, the number of extending
$G$-actions is
\begin{equation}\label{rex:sl2-labelled}
 \sum_{\substack{a,b,c\geq0\\12a+20b+60c=m}}
 \frac{2^m m!}{4^{a+b}a!b!\,120^c c!}.
\end{equation}
\end{theorem}

\begin{proof}
For a transitive action~$G/L$ we must exclude~$-I$ from~$L$. If~$A^2=I$, the minimal polynomial of~$A$ divides~$(x-1)(x+1)$ with distinct roots in~$\mathbb F_5$. Thus~$A$ is diagonalizable. The determinant condition makes its two eigenvalues equal, leaving only~$I$ and~$-I$. By Cauchy's theorem any subgroup avoiding the unique involution has odd order.

There are~$24$ choices for the first column of a determinant-one matrix and~$5$ for the second, hence~$|G|=120$. The possible odd orders are~$1,3,5,15$. A group of order~$15$ would be cyclic since both Sylow subgroups are normal. Its generator would centralize its third power, an element~$u$ of order~$5$. In characteristic five,~$u$ is unipotent and in a suitable basis has matrix~$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$. Its centralizer in~$\GL_2(\mathbb F_5)$ consists of the matrices~$\left(\begin{smallmatrix}a&b\\0&a\end{smallmatrix}\right)$ with~$a\ne0$. Imposing~$a=\pm1$ leaves a centralizer of order~$10$ in~$G$, excluding order~$15$.

Subgroups of orders~$5$ and~$3$ are Sylow subgroups, giving one conjugacy class of each order. Together with the trivial subgroup these exhaust the possibilities. Each free~$N$-orbit has two points, so the three weights~$60/|L|$ are~$12,20,60$. Hence
\[
 \Sigma(G,N)=\langle12,20,60\rangle_{\Nn}
           =\langle12,20\rangle_{\Nn}.
\]
After division by~$4$ the monoid~$\langle3,5\rangle_{\Nn}$ misses~$1,2,4,7$ and contains~$8,9,10$, hence every integer from~$8$ on by addition of~$3$. This gives~\eqref{rex:sl2-spectrum}.

For the automorphism groups we must retain all three transitive types. Take the subgroup of order~$5$ to be
\[
 U=\left\{\begin{pmatrix}1&b\\0&1\end{pmatrix}:b\in\mathbb F_5\right\}.
\]
A normalizer must preserve the unique line fixed by the nonidentity elements of~$U$. Conversely every determinant-one upper triangular matrix normalizes~$U$, so
\[
 N_G(U)=
 \left\{\begin{pmatrix}a&b\\0&a^{-1}\end{pmatrix}:
                       a\in\mathbb F_5^\times,\ b\in\mathbb F_5\right\},
 \qquad N_G(U)/U\cong\mathbb F_5^\times\cong C_4.
\]

For the subgroup of order $3$, put
\[
 B=\begin{pmatrix}0&4\\1&4\end{pmatrix},\qquad
 D=\begin{pmatrix}0&2\\2&0\end{pmatrix}.
\]
Direct multiplication gives
\[
 B^2+B+I=0,\qquad
 D^2=-I,\qquad
 DBD^{-1}=B^{-1}.
\]
The irreducibility of~$x^2+x+1$ over~$\mathbb F_5$ identifies the space with a line over~$\mathbb F_{25}$ on which~$B$ acts by multiplication. Its invertible commuting endomorphisms are~$\mathbb F_{25}^\times$, with determinant the field norm. The norm kernel has order~$6$, giving~$|C_G(B)|=6$. The matrix~$D$ realizes the nonidentity element of~$\Aut(C_3)\cong C_2$ by conjugation. Thus~$N_G(\langle B\rangle)$ has order~$12$. Since~$D^2=-I\notin\langle B\rangle$, its quotient by~$\langle B\rangle$ contains an element of order~$4$, and
\[
       N_G(\langle B\rangle)/\langle B\rangle\cong C_4.
 \]
For the trivial subgroup the normalizer quotient is $G$.
Now Theorem~\ref{rl:thm:multiplicity} gives
\eqref{rex:sl2-groupoid}--\eqref{rex:sl2-labelled}.
\end{proof}

The weight~$60$ can be obtained from either five summands of weight~$12$ or three of weight~$20$. The regular orbit gives a third lift at that multiplicity. In the opposite direction, no combination gives~$4,8,16,28$, although all four pass the virtual test. Even the divisor~$4$ differs from the order of the central extension class.

\begin{corollary}\label{rex:sl2-three-sizes}
For the central extension $1\to C_2\to\SL_2(\mathbb F_5)\to G/N\to1$,
the extension class has order $2$, the least positive liftable multiplicity
is $12$, and the greatest common divisor of the positive liftable
multiplicities is $4$. Every multiple of $4$ at least $32$ lifts.
\end{corollary}
\begin{proof}
A splitting would exhibit a subgroup of order~$60$ meeting~$N$ trivially. Such a subgroup would contain the unique involution by Cauchy's theorem. Hence the class in~$H^2(G/N,C_2)$ with trivial coefficients is nonzero, and has order~$2$ since the coefficient group has exponent~$2$. The multiplicity assertions follow from~$\Sigma(G,N)=\langle12,20\rangle$.
\end{proof}

\subsection{Heisenberg groups and unbounded lifting indices}
\label{rex:sec-heisenberg}

To vary the smallest multiplicity while keeping the period fixed, we can vary the dimension of a symplectic space. The commutator in the associated central extension restricts the dimension of any subspace over which it splits.

Fix an odd prime $p$, an integer $r\geq1$, and a $2r$-dimensional
symplectic vector space $(V,\omega)$ over $\mathbb F_p$.  Define
\[
 G_r=\Heis_r(p)=V\times\mathbb F_p,\qquad
 (v,a)(w,b)=
 \left(v+w,a+b+\tfrac12\omega(v,w)\right).
\]
The commutator $[(v,a),(w,b)]=(0,\omega(v,w))$ identifies the center as $N=\{0\}\times\mathbb F_p\cong C_p$, since $\omega$ is nondegenerate. Thus $G_r/N=V$. The group has order $p^{1+2r}$ and exponent $p$. Set $\Heis_0(p)=C_p$.

We will need both the number of isotropic subspaces of a given dimension and the automorphism group contributed by each one.
For $0\leq k\leq r$, let $\mathcal I_{r,k}$ be the set of
isotropic $k$-dimensional subspaces of $V$, and write
\begin{equation}\label{rex:isotropic-count}
 I_{r,k}=|\mathcal I_{r,k}|
  =\prod_{i=0}^{k-1}
            \frac{p^{2r-i}-p^i}{p^k-p^i},
 \qquad I_{r,0}=1.
\end{equation}

\begin{theorem}[The extraspecial lifting groupoids]
\label{rex:thm-heisenberg}
Let $G_r$ and $N$ be as above.
\begin{enumerate}
 \item The lifting spectrum is
 \begin{equation}\label{rex:heisenberg-spectrum}
       \Sigma(G_r,N)=p^r\Nn.
 \end{equation}
 \item The $G_r$-conjugacy classes of subgroups $L$ with
       $L\cap N=1$ are naturally indexed by all isotropic subspaces
       $W\leq V$. If~$k=\dim W$, the associated transitive~$G_r$-set has~$p^{2r-k}$ regular $N$-orbits and has automorphism group
       $\Heis_{r-k}(p)$.
 \item For every $m$, the groupoid $\mathcal E_m(G_r,N)$ is equivalent to
 \begin{equation}\label{rex:heisenberg-groupoid}
 \coprod_{\substack{(b_W)\in\Nn^{\coprod_{k=0}^r\mathcal I_{r,k}}\\
          \sum_Wp^{2r-\dim W}b_W=m}}
 \BG\left(\prod_{W}
      \bigl(\Heis_{r-\dim W}(p)\wr S_{b_W}\bigr)\right).
 \end{equation}
\end{enumerate}
In particular, if $c_{r,m}$ counts its isomorphism classes and
$\mu_{r,m}$ denotes its groupoid cardinality, then
\begin{align}
 \sum_{m\geq0}c_{r,m}z^m
   &=\prod_{k=0}^r
              (1-z^{p^{2r-k}})^{-I_{r,k}},
       \label{rex:heisenberg-iso-gf}\\
 \sum_{m\geq0}\mu_{r,m}z^m
   &=\exp\left(
       \sum_{k=0}^r
        \frac{I_{r,k}}{p^{1+2r-2k}}z^{p^{2r-k}}
             \right).
       \label{rex:heisenberg-mass-gf}
\end{align}
For one fixed action of $N$ on $mN$, the number of extending
$G_r$-actions is $p^m m!\,\mu_{r,m}$.
\end{theorem}

\begin{proof}
A subgroup~$L$ meeting~$N$ trivially projects injectively to~$V$. All its commutators lie in~$L\cap N$, so~$L$ is abelian, and elementary abelian since the exponent is~$p$. The commutator formula then forces its image~$W$ to be isotropic. Thus~$W\subseteq W^\perp$ and~$\dim W=k\leq r$.

For any such~$W$ the term involving~$\omega$ disappears from the multiplication law on~$\pi^{-1}(W)=W\times\mathbb F_p$. The possible lifts of~$W$ projecting isomorphically onto it are precisely the graphs
\[
 L_{W,f}=\{(w,f(w)):w\in W\},
                  \qquad f\in\operatorname{Hom}_{\mathbb F_p}(W,\mathbb F_p).
\]
There appear to be many choices of~$f$. Conjugation by~$(v,a)$ changes~$f$ to~$f+\omega(v,-)|_W$, and the map
\[
 V\longrightarrow W^*,\qquad v\longmapsto\omega(v,-)|_W
\]
is surjective since any linear form on~$W$ extends to~$V$ and~$\omega$ is nondegenerate. Thus the choice of~$f$ disappears under conjugation. The subspace~$W$ itself survives, since conjugation is trivial on~$V=G_r/N$.

The kernel of this same map computes the normalizer. For~$L_W=W\times\{0\}$ we get
\[
       N_{G_r}(L_W)=W^\perp\times\mathbb F_p.
\]
Quotienting by~$L_W$ replaces~$V$ in the group law by the symplectic space~$W^\perp/W$ of dimension~$2(r-k)$. Hence
\begin{equation}\label{rex:heisenberg-normalizer}
 N_{G_r}(L_W)/L_W
       \cong\Heis_{r-k}(p),
 \qquad
 \bigl|N_{G_r}(L_W)/L_W\bigr|=p^{1+2r-2k}.
\end{equation}
The set~$G_r/L_W$ has~$p^{1+2r-k}$ points, or~$p^{2r-k}$ free~$N$-orbits. All these weights are multiples of~$p^r$, and a Lagrangian subspace realizes~$p^r$. This proves the spectrum assertion by Theorem~\ref{rl:thm:multiplicity}.

It remains to count the subspaces giving each weight. After choosing~$i$ independent pairwise orthogonal vectors spanning~$U$, one can choose the next vector anywhere in~$U^\perp\setminus U$. There are~$p^{2r-i}-p^i$ choices. Dividing the product by~$\prod_{i=0}^{k-1}(p^k-p^i)$, the number of ordered bases of a fixed~$k$-space, gives~\eqref{rex:isotropic-count}. Substitution in Theorem~\ref{rl:thm:multiplicity} gives~\eqref{rex:heisenberg-groupoid} and both generating functions. The factor~$p^m m!$ for a fixed set is the order of the group of~$N$-equivariant changes of identification.
\end{proof}

At the first positive weight the coefficient of the class series counts a familiar set of subspaces.

\begin{corollary}[All minimal lifts]\label{rex:cor-minimal-heisenberg}
The least positive multiplicity for which $mN$ extends to $G_r$
is $m=p^r$.  At this multiplicity, every extension is transitive,
and there are exactly
\[
       I_{r,r}=\prod_{j=1}^r(p^j+1)
\]
isomorphism classes, parametrized by the Lagrangian subspaces of $V$.
Every one has automorphism group $C_p$.  The number of actions
extending one fixed $N$-action on $p^rN$ is
\[
       p^{p^r-1}(p^r)!\prod_{j=1}^r(p^j+1).
\]
\end{corollary}

\begin{proof}
A single transitive summand uses at least~$p^r$ regular~$N$-orbits. Equality requires~$k=r$, so the lift consists of one summand indexed by a Lagrangian subspace. At~$k=r$ each factor in~\eqref{rex:isotropic-count} simplifies to~$p^{r-i}+1$, and~\eqref{rex:heisenberg-normalizer} gives~$C_p$. Dividing the factor for a fixed set by this order and multiplying by the number of subspaces gives the last formula, as in Corollary~\ref{rl:cor:labeled}.
\end{proof}

Call~$\min(\Sigma(G_r,N)\setminus\{0\})$ the lifting index. It counts copies of the regular central action. We can now compare this integer with the cohomological period.

\begin{corollary}[Cohomological period and lifting index]
\label{rex:cor-period-index}
Let $\alpha_r\in H^2(V,\mathbb F_p)$ be the class of
$1\to N\to G_r\to V\to1$.  Its order is $p$, whereas the least
positive element of the lifting spectrum is $p^r$.  Thus, for
fixed $p$, the ratio between this lifting index and the order
of the extension class is unbounded.
\end{corollary}

\begin{proof}
The cochains with coefficients in~$\mathbb F_p$ are vector spaces over that field, so~$p$ kills the cohomology. A split central extension of~$V$ by~$\mathbb F_p$ would be abelian, contradicting the nonzero commutator form. Thus~$\alpha_r$ has exact order~$p$. The ratio of the lifting index to this order is~$p^{r-1}$.
\end{proof}

\begin{remark}[Relation with minimal faithful permutation degree]
\label{rex:remark-minimal-degree}
Counting points instead of orbits gives the minimum~$p^{r+1}$. This is also the minimal faithful permutation degree of~$G_r$. Indeed, for a nontrivial normal subgroup~$D$, conjugation gives~$|D\cap Z(G_r)|\equiv |D|\equiv0\pmod p$. Since the center has order~$p$, the entire center lies in~$D$. A nonempty action free on~$N$ must therefore be faithful. Conversely, a faithful action has some orbit on which~$N$ acts nontrivially. Centrality and prime order make that orbit free over~$N$, so it has at least~$p^{r+1}$ points. A Lagrangian subgroup attains the bound.

This relates the minimum to the theory of faithful permutation representations~\cite{Johnson,EasdownPraeger}. For actions free on the center the same calculation gives every other possible positive degree, namely the multiples of~$p^{r+1}$, and enumerates the actions at each degree.
\end{remark}

\section{Logical realizations and parameter elimination}
\label{lg:section}

The gaps in~$\langle12,20\rangle$ have a logical interpretation. We will construct a two-element set defined with one parameter. The disjoint sum of twelve copies is definably isomorphic, over the parameter, to a set defined without it. This fails for sixteen copies and holds again for twenty. The example will first involve a finite model. We will then see why it survives in a complete theory all of whose models are infinite.

\subsection{The language of a finite torsor}
\label{lg:torsor-subsection}

For a finite group~$G$, we want the left translations to be precisely the automorphisms of a model. We therefore name all the \emph{right} translations. Take a single sort~$U$, unary functions~$r_g:U\to U$ indexed by~$g\in G$, and the following axioms for~$T_G$, universally closing free variables.
\begin{align*}
 &\exists x\,(x=x),\\
 &r_1(x)=x,\qquad r_h(r_g(x))=r_{gh}(x)
       &&(g,h\in G),\\
 &r_g(x)\ne r_h(x)
       &&(g,h\in G,\ g\ne h),\\
 &\forall x\,\forall y\,
       \bigvee_{g\in G}y=r_g(x).
\end{align*}
Thus $U$ is a nonempty free transitive right $G$-set.
The canonical model has $U=G$ and $r_g(x)=xg$.
Write $\mathbf{Fin}^{G}$ for the category of finite left $G$-sets.

\begin{lemma}\label{lg:finite-torsor-model}
The theory $T_G$ has a unique model up to isomorphism.  Every model
has $|G|$ elements, and the automorphism group of the canonical
model is $G$ acting by left multiplication.  The theory is complete.
\end{lemma}

\begin{proof}
A choice of~$a\in U$ gives the isomorphism~$g\mapsto r_g(a)$ from the canonical torsor. Freeness and transitivity give bijectivity, and the composition axiom gives compatibility with every~$r_h$. Changing the chosen point in the canonical model from~$1$ to~$b$ takes~$g=r_g(1)$ to~$r_g(b)=bg$. This accounts for every automorphism, since each commutes with the right translations and is determined by its value at~$1$. All models consequently agree on sentences, so first-order completeness gives the last assertion.
\end{proof}

Although the choice of a base point is arbitrary, the position of one element relative to another is definable. For~$m\geq1$ and~$\mathbf d=(d_2,\ldots,d_m)\in G^{m-1}$, put
\[
 \theta_{\mathbf d}(x_1,\ldots,x_m)
   =\bigwedge_{i=2}^{m}x_i=r_{d_i}(x_1).
\]
For $m=1$ the conjunction is empty. For $m=0$ write $\top$ for the unique empty-tuple pattern.

\begin{lemma}\label{lg:torsor-orbits}
The formulas $\theta_{\mathbf d}$ define precisely the diagonal
left $G$-orbits on $U^m$.  Every invariant subset of a finite
power of the canonical torsor is parameter-free definable.
\end{lemma}

\begin{proof}
A tuple~$(a_1,\ldots,a_m)$ determines~$d_i=a_1^{-1}a_i$. The solutions of~$\theta_{\mathbf d}$ are the tuples~$(b,bd_2,\ldots,bd_m)$ as~$b$ ranges over~$G$, precisely the translates of the given tuple. For~$m\geq1$ there are~$|G|^{m-1}$ choices of~$\mathbf d$. An invariant subset is defined by the disjunction over the corresponding choices, with~$\bot$ for the empty union. In the empty context the unique orbit is defined by~$\top$.
\end{proof}

The same argument applies to relations on quotients once we pass to representatives. This step will also allow us to recognize isomorphisms by their graphs.

\begin{lemma}\label{lg:finite-imaginary-relations}
Let $A_1,\ldots,A_k$ be objects of
$\operatorname{Def}(T_G^{\mathrm{eq}})$, interpreted in the
canonical model.  Every $G$-invariant subset of
$\prod_i A_i(G)$ is parameter-free definable.  In particular,
every $G$-equivariant map between such objects is a definable
map.
\end{lemma}

\begin{proof}
Present each~$A_i$ by a quotient of a finite disjoint sum of definable sets in real contexts. Pull back the relation to the product of these presentations. On each summand the pullback is an invariant subset of a power of~$U$, hence definable by Lemma~\ref{lg:torsor-orbits}. The image of the sum of these subobjects under the product of the quotient maps defines the original relation.

For the graph of an equivariant map, totality and uniqueness hold in the canonical model. Both assertions translate into first-order sentences about real representatives. By Lemma~\ref{lg:finite-torsor-model} they are provable, as required for a morphism of the syntactic pretopos.
\end{proof}

\begin{theorem}\label{lg:finite-pretopos}
Evaluation in the canonical model, with its automorphism action,
induces an equivalence of Boolean pretoposes
\[
 \operatorname{Def}(T_G^{\mathrm{eq}})
       \simeq\mathbf{Fin}^{G}.
\]
For every subgroup $L\leq G$, the transitive action $G/L$ is
realized by the definable quotient $U/E_L$, where
\[
 E_L(x,y)=\bigvee_{\ell\in L}y=r_\ell(x).
\]
\end{theorem}

\begin{proof}
Every real definable set is finite, as are finite sums and quotients of such sets. Evaluation preserves finite limits, finite sums and effective quotients by their interpretation in sets. It is full by Lemma~\ref{lg:finite-imaginary-relations} and faithful by completeness applied to equality of graphs.

To realize a transitive action, observe that the equivalence class of~$g$ under~$E_L$ is exactly~$gL$. Thus left translation on~$U$ induces the required action on~$U/E_L$. Taking a finite coproduct over the orbits of an arbitrary finite~$G$-set realizes that set, proving essential surjectivity.
\end{proof}

\subsection{Restriction and a single parameter}

Keeping the canonical model fixed, let us discard the automorphisms outside~$H\leq G$. The change is already visible in predicates on the real sort.

\begin{proposition}\label{lg:predicate-count}
Let $H\leq G$, and retain only the automorphisms in $H$ of the
canonical model.  The equivariant sheaf topos of this one-object
groupoid is the category of $H$-sets, and its coherent part is
$\mathbf{Fin}^{H}$.  On coherent objects the induced restriction
is
\[
 \mathbf{Fin}^{G}\longrightarrow\mathbf{Fin}^{H}.
\]
If $2$ has the trivial action, then
\[
 |\operatorname{Hom}_H(U,2)|=2^{[G:H]},\qquad
 |\operatorname{Hom}_G(U,2)|=2.
\]
More generally, for every $m\geq1$,
\[
 |\operatorname{Hom}_H(U^m,2)|
   =2^{[G:H]|G|^{m-1}},\qquad
 |\operatorname{Hom}_G(U^m,2)|
   =2^{|G|^{m-1}}.
\]
\end{proposition}

\begin{proof}
An equivariant sheaf on this one-object discrete groupoid is an~$H$-set. Since~$H$ is finite, the compact objects are the finite~$H$-sets, which are coherent. The functor restricts the automorphism action.

A map to~$2$ amounts to choosing the orbits on which its value is~$1$. On~$U$ these orbits are the~$[G:H]$ cosets~$Hg$, whereas~$G$ has only one orbit. On~$U^m$ an element fixing a tuple fixes its first coordinate, so the diagonal action is free. The number of orbits is~$|G|^m/|H|=[G:H]|G|^{m-1}$ for~$H$ and~$|G|^{m-1}$ for~$G$. Each orbit contributes an independent factor of two.
\end{proof}

Restriction is conservative, since it leaves the underlying functions unchanged. Yet for proper~$H$ it adds~$2^{[G:H]}-2$ unary predicates to the two subobjects~$0$ and~$U$ supplied by parameter-free syntax. We can obtain just these additional predicates by naming one imaginary element, the point~$H$ of~$U/E_H=G/H$.

Indeed, its stabilizer is~$H$. Conversely, given an~$H$-invariant relation~$D$ on a product of parameter-free imaginary objects, form the family of pairs~$(gH,gx)$ with~$x\in D$. This family is~$G$-invariant and hence definable by Lemma~\ref{lg:finite-imaginary-relations}. Its fibre at the named point is~$D$, since~$Hx\subseteq D$ for~$x\in D$. The argument applies in particular to a graph supported on that fibre.

Now take~$G=\SL_2(\mathbb F_5)$ and~$H=N=\{I,-I\}$. The fibre of~$U\to U/E_N$ at~$N$ carries the regular action of~$N$. If a sum of~$m$ copies of the fibre is isomorphic over this parameter to a parameter-free imaginary, the isomorphism gives an~$N$-equivariant bijection to the restriction of a~$G$-set. Conversely, a lift gives a parameter-free imaginary by Theorem~\ref{lg:finite-pretopos}, and the family just constructed defines the graph of the bijection over~$N$. By Theorem~\ref{rex:thm-sl2} the parameter can therefore be eliminated up to definable isomorphism exactly for~$m\in\langle12,20\rangle$.

\subsection{Adding an infinite equality sort}
\label{lg:infinite-subsection}

Could quantification over a new infinite sort supply a finite imaginary that removes one of these gaps? Enlarge~$T_G$ by a sort~$V$ carrying only equality, with no symbols connecting it to~$U$. Require~$n$ distinct elements of~$V$ for each~$n\geq1$. Write~$T_{G,\infty}$ for this theory and fix a countably infinite set~$\Omega$, giving the model
\[
 M=(G,\Omega).
\]

If $\pi$ is a partition of $\{1,\ldots,n\}$, let
\[
 \eta_\pi(y_1,\ldots,y_n)
 =\bigwedge_{i\sim_\pi j}y_i=y_j
       \ \wedge\!
   \bigwedge_{i\not\sim_\pi j}y_i\ne y_j.
\]
The empty-context formula is again $\top$.

\begin{lemma}\label{lg:mixed-normal-form}
Every formula of $T_{G,\infty}$ with free variables
$\mathbf x\in U^m$ and $\mathbf y\in V^n$ is equivalent,
modulo $T_{G,\infty}$, to a finite disjunction of formulas
\[
 \theta_{\mathbf d}(\mathbf x)\wedge\eta_\pi(\mathbf y).
 \tag{$\dagger$}\label{lg:pattern}
\]
The theory is complete and has a unique countable model up
to isomorphism.  Moreover,
\[
 \operatorname{Aut}(M)=G\times\operatorname{Sym}(\Omega),
\]
with $G$ discrete and $\operatorname{Sym}(\Omega)$ carrying
the topology of pointwise convergence.  The formulas
\eqref{lg:pattern} define exactly its orbits on real tuples.
\end{lemma}

\begin{proof}
Every term of sort~$U$ reduces to~$r_g(x_i)$, so a torsor pattern determines all atomic formulas on~$U$. A partition determines the equalities on~$V$, and there are no mixed atoms. The patterns form a finite partition of each context in every model. Unions of its parts thus suffice for all Boolean combinations.

For existential quantification we must check that every tuple satisfying a projected pattern extends to a tuple of the given pattern. On~$U$, deleting any coordinate other than the first simply drops its label. Deleting the first makes the second the base point, with new labels~$d_2^{-1}d_i$ for~$i\geq3$. One recovers the deleted entry by applying~$r_{d_2^{-1}}$ to the new base point. If there is no remaining entry, nonemptiness supplies the witness. On~$V$ the projection restricts the partition. A surviving member of the deleted entry's block determines its value, and for a singleton block infinitude supplies a value distinct from all remaining entries. Thus projection takes each pattern onto a pattern, proving the normal form by induction.

The unique empty pattern is realized, so every sentence is equivalent to~$\top$ or~$\bot$. Each sort separately has a unique interpretation up to isomorphism in a countable model. The sorts vary independently, giving the stated product of automorphism groups with the product topology. Left translations act transitively on each torsor pattern, and every bijection of finite subsets of~$\Omega$ extends to a permutation. Thus each mixed pattern is a single orbit.
\end{proof}

\begin{lemma}\label{lg:imaginary-orbits-definable}
Let $A_1,\ldots,A_k$ be objects of $\operatorname{Def}(T_{G,\infty}^{\mathrm{eq}})$. Every
$\operatorname{Aut}(M)$-invariant subset of
$\prod_i A_i(M)$ is parameter-free definable.
Every imaginary object has a continuous automorphism action
with finitely many orbits.  Every equivariant map between
imaginary objects is a parameter-free definable map.
\end{lemma}

\begin{proof}
Use real presentations as in Lemma~\ref{lg:finite-imaginary-relations}. A real context may now be infinite, but Lemma~\ref{lg:mixed-normal-form} gives only finitely many orbits. On pulling the relation back to the product of the presentations, each summand is therefore defined by a finite disjunction of formulas~\eqref{lg:pattern}. Taking the image under the quotient maps defines the given relation. For a graph, completeness from Lemma~\ref{lg:mixed-normal-form} again proves totality and uniqueness after translation to representatives.

A finite sum of the presentations has finitely many orbits, and passing to a quotient can only merge orbits. The stabilizer of each imaginary element contains the open pointwise stabilizer of a real representative. This proves continuity on the discrete imaginary set.
\end{proof}

\begin{proposition}\label{lg:whole-finitary-category}
Let $K=G\times\operatorname{Sym}(\Omega)$.  Evaluation gives
an equivalence
\[
 \operatorname{Def}(T_{G,\infty}^{\mathrm{eq}})
   \simeq\operatorname{FinOrb}(K),
\]
where $\operatorname{FinOrb}(K)$ denotes continuous actions
on discrete sets with finitely many orbits.
\end{proposition}

\begin{proof}
Lemma~\ref{lg:imaginary-orbits-definable} gives the stated target and fullness. Faithfulness follows from completeness, and evaluation preserves the pretopos operations.

Given a transitive continuous action~$K/L$, openness of~$L$ gives a finite real tuple~$\mathbf a$ with~$K_{\mathbf a}\subseteq L$. The mixed normal form defines~$D=K\mathbf a$, which identifies with~$K/K_{\mathbf a}$. Although we do not yet have a definition of the target of
\[
 K/K_{\mathbf a}\twoheadrightarrow K/L
\]
we have an invariant kernel relation on~$D$. By Lemma~\ref{lg:imaginary-orbits-definable} this relation is definable. Its imaginary quotient realizes~$K/L$, and finite disjoint sums now give essential surjectivity.
\end{proof}

\subsection{Finite imaginaries as sums of torsor quotients}

The new sort contributes many infinite orbits. Its effect on finite sets is determined by the following observation.

\begin{lemma}\label{lg:symmetric-finite-actions}
Every continuous action of $\operatorname{Sym}(\Omega)$ on
a finite discrete set is trivial.
\end{lemma}

\begin{proof}
Let~$N$ be the kernel of the continuous homomorphism~$\rho:\operatorname{Sym}(\Omega)\to\operatorname{Sym}(X)$ defined by the action. Since~$X$ is finite, $N$ is open and closed. Thus~$N$ contains the pointwise stabilizer of some finite~$F\subseteq\Omega$, in particular a transposition supported outside~$F$. By normality it contains every transposition and hence every finitely supported permutation.

These permutations are dense. Given~$\sigma$ and a finite set~$E$, extend~$\sigma|_E$ to a permutation of~$E\cup\sigma(E)$ and then by the identity on its complement. The resulting permutation agrees with~$\sigma$ on~$E$. Closedness now gives~$N=\operatorname{Sym}(\Omega)$.
\end{proof}

\begin{definition}\label{lg:finite-imaginary-part}
Let $\mathcal B_{G,\infty}^{\mathrm{fin}}$ be the full
subcategory of
$\operatorname{Def}(T_{G,\infty}^{\mathrm{eq}})$ consisting
of objects $A$ for which $A(M)$ is finite.  An equivalent
condition is that $T_{G,\infty}^{\mathrm{eq}}$ proves
$|A|=n$ for some nonnegative integer $n$.
\end{definition}

Indeed, the assertion that an imaginary sort has exactly~$n$ elements translates to a sentence about representatives. By completeness it holds in every model if it holds in~$M$. The finite objects form a Boolean pretopos since finite limits, finite sums, subobjects and effective quotients preserve finiteness in~$M$.

\begin{theorem}\label{lg:infinite-finite-part}
Evaluation induces an equivalence of Boolean pretoposes
\[
 \mathcal B_{G,\infty}^{\mathrm{fin}}
          \simeq\mathbf{Fin}^{G}.
\]
Every finite parameter-free imaginary object is
parameter-free definably isomorphic to a finite disjoint
sum of torsor quotients $U/E_L$, with $L\leq G$.
Under these equivalences the inclusion of the torsor
language induces an equivalence
\[
 \operatorname{Def}(T_G^{\mathrm{eq}})
       \xrightarrow{\sim}\mathcal B_{G,\infty}^{\mathrm{fin}}.
\]
\end{theorem}

\begin{proof}
For a finite imaginary~$A$, continuity from Lemma~\ref{lg:imaginary-orbits-definable} allows us to apply Lemma~\ref{lg:symmetric-finite-actions}. Only~$G$ acts on~$A(M)$, so between finite imaginaries any~$G$-equivariant map is equivariant under the whole product group. Its graph is definable by Lemma~\ref{lg:imaginary-orbits-definable}. Thus evaluation into~$\mathbf{Fin}^{G}$ is full, and it remains faithful and exact.

Every finite~$G$-set is a finite sum of orbits~$G/L$, realized already by~$U/E_L$. In particular, decomposing~$A(M)$ in this way gives an equivariant bijection from a sum of torsor quotients to~$A(M)$. Fullness defines the bijection and its inverse without parameters, and faithfulness makes the resulting maps inverse in the pretopos. Under this equivalence and Theorem~\ref{lg:finite-pretopos}, the inclusion of languages acts as the identity on~$\mathbf{Fin}^{G}$.
\end{proof}

\begin{remark}\label{lg:finite-versus-whole}
One can see intrinsically why the whole pretopos cannot be equivalent to~$\mathbf{Fin}^{G}$. In~$V^n$ the complement of the union of the pairwise diagonals is noninitial for every~$n\geq1$. An equivalence of Boolean pretoposes preserves this construction and reflects the initial object. For a finite image~$X$ of~$V$ the same complement in~$X^n$ would be empty as soon as~$n>|X|$.
\end{remark}

\begin{corollary}\label{lg:infinite-symmetry-restriction}
In the countable model of $T_{G,\infty}$, replace the full
automorphism group
$G\times\operatorname{Sym}(\Omega)$ by
$H\times\operatorname{Sym}(\Omega)$.  On finite continuous
actions the resulting semantic restriction is precisely
\[
 \mathbf{Fin}^{G}\longrightarrow\mathbf{Fin}^{H}.
\]
In particular, all predicate counts of
Proposition~\ref{lg:predicate-count} remain valid, although
every model of the underlying complete theory is infinite.
\end{corollary}

\begin{proof}
Lemma~\ref{lg:symmetric-finite-actions} applies to the second factor of both product groups. Restriction on finite actions therefore acts by~$H\leq G$ on the first factor. In particular~$U$ and its powers give exactly the actions counted in Proposition~\ref{lg:predicate-count}.
\end{proof}

Return to the fibre over~$N$ in the example of~$\SL_2(\mathbb F_5)$. Any parameter-free imaginary isomorphic to~$m$ copies of this fibre has~$2m$ elements in~$M$. Theorem~\ref{lg:infinite-finite-part} brings it back to the torsor language. An isomorphism over~$N$ still has to commute with~$N$, and every isomorphism constructed in the torsor language is still available. Thus even in the absence of finite models the excluded multiples of four are exactly~$4,8,16,28$.

\section{Questions about the lifting criterion}\label{sec:questions}

The missing multiplicity $16$ has two quite different descriptions.
It is the difference $2\cdot20-2\cdot12$, but it cannot be made by
adding twelves and twenties. For a general inclusion $H\leq G$
of finite groups, write the restriction of each transitive $G$-set
as a column of $H$-orbit counts. The vectors that lift are exactly
the nonnegative integral combinations of the columns. Normality
separates the calculation by orbits of types. Without normality,
which inclusions give a saturated monoid, containing every point of
its rational cone in its integral span?

A different question is how far one must go in a profinite
presentation to be sure of the answer. Suppose $E$ is given by an
explicit sequence of finite groups with surjective transition maps,
together with the projections of its finite normal subgroup $W$.
Once $W$ injects, the lifting monoids of the stages increase.
Proposition~\ref{rex:prop-profinite-spectrum} proves stabilization,
since its finite quotient factors through some stage. What data on
the system give a computable bound for that stage?
Proposition~\ref{prop:bounded-lifts} asks when a single quotient
retains every lift up to a prescribed multiplicity.

Finally, the punctured set in Section~\ref{pe:subsection} could be
presented by pairs. For the color class of Example~\ref{ex:red-blue},
even this first step failed. Corollary~\ref{cor:atlas-stabilizers}
tests the existence of an atlas for a transitive action by following
one open subgroup through all its conjugates. For a groupoid the
stabilizers vary over the object space. What condition on that
variation ensures that every coherent object has a finite source
atlas?

\appendix
\section{Exact finite calculations}\label{app:computations}

Two ingredients enter the series for a finite group. We need the restriction weight of each admissible transitive set and the order of its automorphism group. The supplementary program \texttt{finite\_lifting.py} obtains both from a multiplication table. It uses only the Python standard library and exact arithmetic. Running \texttt{python3 finite\_lifting.py} writes the subgroup counts, orbit data and series coefficients to standard output, reproduced in \texttt{finite\_results.json}.

Starting with the identity subgroup, the program enlarges each subgroup~$L$ already found by adjoining one element at a time. Since adjoining~$\ell g$ for~$\ell\in L$ has the same effect as adjoining~$g$, one representative of each right coset~$Lg$ suffices. Adjoining successive generators reaches every subgroup. The program then takes conjugacy classes and computes normalizers. For the mass coefficients it uses the recurrence obtained by formally differentiating~\eqref{rl:eq:mass-generating},
\begin{equation*}
 \mu_0=1,\qquad n\mu_n=\sum_{L:\,w_L\le n}\frac{w_L}{a_L}\mu_{n-w_L}\qquad(n\geq1)\,.
\end{equation*}

For~$\SL_2(\mathbb F_5)$ the determinant-one matrices give~$120$ elements and the enumeration gives~$76$ subgroups. Those meeting the center trivially fall into three classes.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$|L|$ & conjugates of $L$ & $|N_G(L)|$ & $w_L$ & $|N_G(L)/L|$\\
\midrule
1 & 1 & 120 & 60 & 120\\
3 & 10 & 12 & 20 & 4\\
5 & 6 & 20 & 12 & 4\\
\bottomrule
\end{tabular}
\end{center}
The rows give the three factors in~\eqref{rex:sl2-gfs}. At multiplicity~$60$ all three weights contribute. The three classes of lifts consist respectively of one regular~$G$-orbit, three~$G/C_3$-orbits and five~$G/C_5$-orbits. Through multiplicity~$100$ the missing multiples of four are~$4,8,16,28$. The absence of further gaps follows from Theorem~\ref{rex:thm-sl2}.

For~$\Heis_1(3)$ the program uses upper unitriangular coordinates. Replacing~$z$ by~$z-xy/2$ gives the symmetric coordinates of Section~\ref{rex:sec-heisenberg}. Among the~$19$ subgroups of this group of order~$27$, the trivial subgroup and four conjugacy classes of subgroups of order~$3$ meet the center trivially. The trivial subgroup gives weight~$9$ and automorphism group of order~$27$. Each of the other four classes gives weight~$3$ and automorphism group of order~$3$. Hence
\[
 \sum_m c_{1,m}z^m=\frac{1}{(1-z^3)^4(1-z^9)},\qquad
 \sum_m\mu_{1,m}z^m=\exp\left(\frac{4z^3}{3}+\frac{z^9}{27}\right).
\]
The program also computes the cyclic examples~$C_{p^2}\supset C_p$ for~$p=2,3,5$ and evaluates the isotropic-subspace counts in~\eqref{rex:isotropic-count} by integer arithmetic.

\printbibliography
\end{document}